\documentclass[12pt]{article}
\usepackage{mathrsfs}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsfonts}
\usepackage{mathtools}
\usepackage[letterpaper,top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage{enumitem}
\usepackage{esint}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\hypersetup{pdftitle={Parabolic Harnack Constants and a Dimension Threshold for Nonlocal Drift-Diffusion},pdfauthor={Zhenyu Sun},pdfsubject={Nonlocal parabolic equations and Harnack inequalities},pdfkeywords={nonlocal diffusion, incompressible drift, energy solutions, Harnack inequality}}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{example}[theorem]{Example}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathcal E}
\newcommand{\B}{\mathcal B}
\newcommand{\C}{\mathcal C}
\newcommand{\X}{\mathcal X}
\newcommand{\D}{\mathcal D}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dx}{\,\mathrm dx}
\newcommand{\dy}{\,\mathrm dy}
\newcommand{\dt}{\,\mathrm dt}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\esssup}{\operatorname*{ess\,sup}}
\newcommand{\essinf}{\operatorname*{ess\,inf}}
\newcommand{\osc}{\operatorname*{ess\,osc}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\one}{\mathbf1}
\newcommand{\Hs}{H^s(\R^n)}
\newcommand{\Hms}{H^{-s}(\R^n)}
\title{Parabolic Harnack Constants and a Dimension Threshold for Nonlocal Drift--Diffusion}
\author{Zhenyu Sun\thanks{\href{mailto:sunzhenyu@neuq.edu.cn}{sunzhenyu@neuq.edu.cn}}}
\affil{School of Mathematics and Statistics, Northeastern University at Qinhuangdao, Qinhuangdao 066004, China}
\date{December 15, 2026}

\begin{document}
\maketitle

\begin{abstract}
We study parabolic equations of order $\alpha\in[1,2)$ with a time-dependent symmetric jump measure and a bounded divergence-free drift. Under local fractional coercivity and a bound on the intensity of long jumps, we compare three optimal constants at bounded scales. The three estimates are upper jumping smoothness, the parabolic Harnack inequality, and a bound on the past supremum by a future average tested only on short exterior pulses. The optimal Harnack constant is bounded above and below by structural multiples of the jump constant. In particular, the pulse estimate forces the jump measure to have a density at almost every time. The proof uses an energy limit at the end of a pulse and a lower bound for a backward Dirichlet solution to control incoming mass. Without upper jumping smoothness, we obtain a weak Harnack inequality and a continuity modulus for locally bounded solutions with a time-integrable exterior tail. We also identify a dimension threshold for solutions with global spatial energy that solve the equation only locally. Below $n=2\alpha$ they are locally H\"older continuous without a tail assumption. For $n\geq2\alpha$ we construct an unbounded solution whose exterior tail is uniformly bounded in time for the fixed radii $1/2$ and $1$.

\medskip
\noindent\textbf{Keywords.} Nonlocal parabolic equation, incompressible drift, upper jumping smoothness, parabolic Harnack inequality, H\"older continuity.

\smallskip
\noindent\textbf{2020 Mathematics Subject Classification.} 35R09, 35B65, 35K90, 31B05.
\end{abstract}

\tableofcontents

\section{Introduction}

For a nonlocal parabolic equation, exterior values can change the interior solution on arbitrarily short time intervals. A Harnack inequality compares the largest effect of such an input in a past cylinder with the smallest value of the solution in a later one. How much spatial concentration of the jumps can this comparison tolerate? We study this question for
\begin{equation}\label{eq:pde}
 \partial_tu+b(t,x)\cdot\nabla u+\mathcal L_tu=f,
 \qquad \alpha=2s\in[1,2),
\end{equation}
where $\mathcal L_t$ is a symmetric jump operator of order $\alpha$ and $b$ is a bounded incompressible field. Both coefficients may be merely measurable in time. We keep the drift fixed when testing the equation.

Our main result, Theorem~\ref{thm:criterion}, compares the best Harnack constant with the largest ratio of a jump density to its spatial average at one endpoint. The comparison holds on each bounded range of scales and is linear in this ratio. The lower bound uses only solutions generated by a single short exterior pulse. In fact, a bound by a \emph{future average} for this family already implies the estimate by a \emph{future infimum} for all nonnegative local solutions. The test rules out a singular part of the jump measure on any set of times of positive measure. The constants are uniform over all scales at the critical order $\alpha=1$ if the jump condition is uniform.

\subsection{Background and proof strategy}

For autonomous symmetric jump processes, Bass and Levin~\cite{BassLevin2002} proved Harnack inequalities under two-sided jump bounds. Chen, Kumagai, and Wang~\cite[Proposition~3.3]{ChenKumagaiWang2020} derived upper jumping smoothness from the parabolic Harnack inequality as part of their characterization for symmetric Dirichlet forms. Liu and Murugan~\cite{LiuMurugan2022} showed that the Harnack inequality itself forces the existence of a jump density for symmetric pure jump processes. Liu~\cite[Proposition~3.1]{Liu2025} proved the necessity of upper jumping smoothness analytically using short exterior inputs and the killed semigroup. In the time-dependent problem a single semigroup is unavailable, and transport introduces a skew part in the form. We recover the instantaneous jump measure by taking a strong $L^2$ limit at Lebesgue times. For a pulse of duration $h$, the jump and transport terms integrated against a fixed smooth spatial test are respectively $O(\sqrt h)$ and $O(h)$. Mass contraction in the ball then bounds the future average by the mass at the end of the pulse.

For time-dependent kernels, Felsinger and Kassmann~\cite{FelsingerKassmann2013} obtained weak Harnack and H\"older estimates under form assumptions. Str\"omqvist~\cite{Stromqvist2019} treated solutions that may change sign outside the cylinder. Kassmann and Weidner~\cite{KassmannWeidner2024} proved the parabolic Harnack inequality using time-integrated tails and isolated the role of upper jumping smoothness in passing from weak to full Harnack estimates. For globally nonnegative solutions on the whole space, Liao and Weidner proved a Widder-type theorem and fundamental solution estimates~\cite{LiaoWeidner2025}. In our sufficient estimate, the principal issue is to keep the jump constant out of all iterations. We first control the space-time integral of incoming mass with no jump smoothness assumption. The key test is a backward solution with unit source. A local energy argument and weak Harnack bound this test from below away from the boundary. Spatial averaging then costs exactly one factor of the jump constant.

Critical drift regularity for fractional diffusion plays a central role in the work of Caffarelli and Vasseur~\cite{CaffarelliVasseur2010}. Chen and Zhang~\cite{ChenZhang2025} obtained Harnack estimates for the fractional Laplacian with critical and supercritical drifts. Liao~\cite[Definition~1.1]{Liao2025} studied pointwise comparable kernels and scale-invariant drift classes, requiring a locally square-integrable spatial gradient of the solution. We work throughout in fractional energy spaces. At $\alpha=1$, skew-symmetry and interpolation justify nonlinear testing with only half a spatial derivative. The same space accommodates the exterior pulses used in the converse.

For the weak Harnack estimate, the only bounds on the symmetric jumps are local coercivity and a row bound. It gives a continuity modulus with an $L^1$ time tail for locally bounded solutions. Liao~\cite[Theorem~1.1]{Liao2024} established the corresponding endpoint phenomenon for a class of nonlocal parabolic $p$-Laplace equations. See also the parabolic De Giorgi classes of Ciani and Nakamura~\cite{CianiNakamura2026}. We quantify the effect of each earlier scale by a geometric weight.

Theorem~\ref{thm:threshold} gives a sharp alternative for the energy class. Below $n=2\alpha$, a mixed space-time level-set estimate gives local boundedness, and the $L^2$ to $L^\infty$ smoothing rate is integrable in time. At and above this threshold, an exterior pulse near the boundary first enters a thin interior region and then travels by a long jump to the observation ball. At equality the energy costs of successive inputs are summable, while their effects add up to a divergent harmonic series.

\subsection{Kernel assumptions and notation}

Write $B_r=B_r(0)$ when the center is the origin, and let $\fint$ denote the integral divided by the measure of its domain. For a ball $D\subset\R^n$ put
\[
 [v]_{s,D}^2=\iint_{D\times D}\frac{|v(x)-v(y)|^2}{|x-y|^{n+2s}}\dx\dy,
 \qquad [v]_s=[v]_{s,\R^n}.
\]
The norm on $\Hs$ is $(\|v\|_2^2+[v]_s^2)^{1/2}$.

Let $\nu_t(x,\dy)$ be a measurable nonnegative Borel kernel on $\R^n$ with no mass at $x$. Assume that $\dx\,\nu_t(x,\dy)$ is symmetric for almost every $t$. We write
\begin{equation}\label{eq:forms}
 \E_{t,D}(v,w)=\frac12\int_D\!\int_D
 (v(x)-v(y))(w(x)-w(y))\nu_t(x,\dy)\dx,
 \qquad \E_t=\E_{t,\R^n}.
\end{equation}
On a common set of times of full measure assume, with $\lambda,\Lambda>0$,
\begin{align}
 \E_{t,D}(v,v)&\geq\lambda[v]_{s,D}^2
 &&\text{for every ball $D$ and $v\in H^s(D)$},\label{eq:lower}\\
 \esssup_x\nu_t(x,B_r(x)^c)&\leq\Lambda r^{-\alpha}
 &&\text{for every $r>0$}.\label{eq:row}
\end{align}
One may first impose \eqref{eq:row} at rational radii and then take increasing limits of radii. Off every neighborhood of the diagonal both marginals are absolutely continuous by symmetry and \eqref{eq:row}. The forms are thus independent of the Lebesgue representatives. In Section~\ref{sec:variational} we derive
\begin{equation}\label{eq:upper}
 \E_t(v,v)\leq C(n,s)\Lambda[v]_s^2\qquad(v\in\Hs).
\end{equation}
When the jump measure has a density we write $\nu_t(x,\dy)=K(t;x,y)\dy$. For the drift we assume
\begin{equation}\label{eq:drift}
 b\in L^\infty((0,T)\times\R^n;\R^n),\qquad \operatorname{div}_x b=0
 \quad\text{in distributions}.
\end{equation}
All spatial suprema and infima of measurable functions are essential extrema.

For $z_0=(t_0,x_0)$, define the ambient cylinder $\C_R$, the past and future cylinders $P_R$ and $F_R$, and the smaller past cylinder $H_R$ by
\begin{align}
 \C_R(z_0)&=(t_0-4R^\alpha,t_0+R^\alpha)\times B_{4R}(x_0),\label{eq:cyl}\\
 P_R(z_0)&=(t_0-3R^\alpha,t_0-R^\alpha)\times B_{2R}(x_0),\nonumber\\
 F_R(z_0)&=(t_0,t_0+R^\alpha)\times B_R(x_0),\nonumber\\
 H_R(z_0)&=(t_0-\tfrac52R^\alpha,t_0-2R^\alpha)\times B_R(x_0).\nonumber
\end{align}
We require the equation in the open cylinder. All tests are interior, with estimates at open time endpoints obtained by exhaustion. The rescaled drift has norm
\begin{equation}\label{eq:dimensionless}
 M_R=R^{\alpha-1}\|b\|_{L^\infty(\C_R)}.
\end{equation}
Structural constants depend only on $n,s,\lambda,\Lambda$ and, in local estimates, on an upper bound for the rescaled drift norm. On $\C_R$ this norm is $M_R$, and on a backward cylinder $Q_R$ it is $R^{\alpha-1}\|b\|_{L^\infty(Q_R)}$. We indicate any further dependence.

For concentric balls with $r<\rho$, define
\begin{equation}\label{eq:theta}
 \Theta(v;t,r,\rho)=
 \esssup_{x\in B_r(x_0)}\int_{\R^n\setminus B_\rho(x_0)}|v(t,y)|\nu_t(x,\dy).
\end{equation}
Here and below we omit the common center when it is clear. The weak Harnack inequality involves the negative tail
\begin{equation}\label{eq:negative-tail}
 T_R^-(u)=\int_{t_0-4R^\alpha}^{t_0+R^\alpha}\Theta(u_-;t,3R,4R)\dt.
\end{equation}
Under parabolic rescaling, $T_R^-(u)$ has the same scaling as $u$. For a bounded function $v$, the row bound \eqref{eq:row} gives
\begin{equation}\label{eq:boundedtail}
 \Theta(v;t,r,\rho)\leq\Lambda(\rho-r)^{-\alpha}\|v(t)\|_\infty.
\end{equation}

\subsection{The quantitative criterion}

Write $\X(I)=L^\infty(I;L^2(\R^n))\cap L^2(I;\Hs)$ on a finite interval $I$. A local solution on $I\times D$ is tested only inside that cylinder, as in Definition~\ref{def:local}. The function itself is defined on the full slab $I\times\R^n$. In the following comparison take coefficients on the whole time axis, with \eqref{eq:drift} on $\R\times\R^n$, and fix $0<L<\infty$. The three constants below are infima over admissible constants in $[1,\infty)$, with value $+\infty$ for an empty class.

\begin{definition}[Upper jumping smoothness]\label{def:ujs}
Let $\mathsf J(L)$ be the least $C_J$ such that $\nu_t(x,\dy)$ has a jointly measurable density $K(t;x,y)$ for almost every $(t,x)$ and
\begin{equation}\label{eq:ujs}
 K(t;x,y)\leq C_J\fint_{B_r(x)}K(t;z,y)\dd z,
 \qquad 0<r\leq\min\{L,|x-y|/4\},
\end{equation}
for almost every $(t,x,y)$ and all indicated radii. We call \eqref{eq:ujs} upper jumping smoothness up to $L$.
\end{definition}

For $R\leq L$, let $I\times D=\C_R(z_0)$. Let $\mathsf H(L)$ be the least $H$ for which
\begin{equation}\label{eq:homH}
 \esssup_{H_R}u\leq H\essinf_{F_R}u
\end{equation}
holds in every such cylinder for all $u\in\X(I)$ solving \eqref{eq:pde} there with $f=0$ and $u\geq0$ on the full slab. In particular the equation need only hold in the open cylinder.

To define the last constant, choose $0\leq g\in C_c^\infty(\R^n\setminus\overline D)$ and an interval $[\tau,\tau+h]$ inside the time projection of $H_R$, with $h>0$. Prescribe zero initial data in $D$ and exterior values
\begin{equation}\label{eq:pulsedata}
 u_h(t,y)=h^{-1}\one_{(\tau,\tau+h)}(t)g(y),\qquad y\in D^c.
\end{equation}
Inside $D$ take the zero-exterior energy solution driven by this input, as constructed in Section~\ref{sec:pulses}. Let $\mathsf P(L)$ be the least $P$ for which these solutions all satisfy
\begin{equation}\label{eq:pulsetest}
 \esssup_{H_R}u_h\leq P\fint_{F_R}u_h\dx\dt.
\end{equation}

\begin{theorem}[Quantitative Harnack criterion]\label{thm:criterion}
Under \eqref{eq:lower}, \eqref{eq:row} and \eqref{eq:drift}, for a fixed drift,
\begin{equation}\label{eq:criterion}
 4^{-n}\mathsf J(4L)\ \leq\ \mathsf P(L)\ \leq\ \mathsf H(L)\
 \leq\ C\,\mathsf J(L).
\end{equation}
Here $C$ depends only on $n,s,\lambda,\Lambda$ and an upper bound for $L^{\alpha-1}\|b\|_\infty$. Thus $\mathsf J(L)$, $\mathsf P(L)$ and $\mathsf H(L)$ are finite simultaneously. When $\alpha=1$ the comparison also holds with $L=\infty$.
\end{theorem}

The first inequality follows from the response at the end of a pulse (Section~\ref{sec:pulses}). The middle inequality follows because the pulse solutions are nonnegative and the infimum is bounded by the average. We prove the last inequality with a source term in Section~\ref{sec:full}. Example~\ref{ex:concentrated} shows that the dependence on $\mathsf J(L)$ has the correct order.

\begin{theorem}[Single-cylinder estimate]\label{thm:main-h}
Assume \eqref{eq:ujs} up to $R$ on the time interval $I$ of $\C_R(z_0)$. Let $u\in\X(I)$ solve \eqref{eq:pde} in this cylinder with $f\in L^\infty(\C_R)$, and suppose $u\geq0$ on the full slab. Then
\begin{equation}\label{eq:fullh}
 \esssup_{H_R(z_0)}u\leq C C_J\left(\essinf_{F_R(z_0)}u+R^\alpha\|f\|_{L^\infty(\C_R)}\right).
\end{equation}
Here $C$ is structural and independent of $C_J$.
\end{theorem}

On a finite time interval the converse tests only cylinders that fit inside the interval. The precise local conclusion is \eqref{eq:measuredomination} below. The restriction on $L$ for $\alpha>1$ reflects the growth of $M_R$ at large scales, as Example~\ref{ex:drift} illustrates.

\subsection{Energy solutions and regularity without jump smoothness}

Write
\[
 \X_T=L^\infty(0,T;L^2(\R^n))\cap L^2(0,T;\Hs).
\]
For $u_0\in L^2$ and $f\in L^2(0,T;\Hms)$, a distributional energy solution is a function $u\in\X_T$ such that
\begin{equation}\label{eq:distributional}
\begin{aligned}
 &-\int_0^T\!\int u\,\partial_t\phi\dx\dt
 -\int_0^T\!\int u\,b\cdot\nabla\phi\dx\dt
 +\int_0^T\E_t(u,\phi)\dt
 \\
 &\qquad=\int_0^T\ip f\phi\dt+\int u_0\phi(0)\dx
\end{aligned}
\end{equation}
for every $\phi\in C_c^\infty([0,T)\times\R^n)$. Definition~\ref{def:local} specifies the local variational inequalities. For distributional energy solutions the equation implies the local time regularity required there.

\begin{theorem}[Energy solutions and approximation]\label{thm:main-energy}
Under \eqref{eq:lower}, \eqref{eq:row} and \eqref{eq:drift}, for every $u_0\in L^2$ and $f\in L^2(0,T;\Hms)$ there is a unique distributional solution $u\in\X_T$ with initial trace $u_0$. It belongs to
\[
 L^2(0,T;\Hs)\cap H^1(0,T;\Hms)\cap C([0,T];L^2).
\]
It satisfies the energy identity \eqref{eq:energyidentity} and the renormalized testing formulas of Section~\ref{sec:variational}. If $f$ is locally bounded, it also satisfies the truncation inequalities of Proposition~\ref{prop:caccioppoli}. Let $u_\varepsilon$ solve
\[
 \partial_tu_\varepsilon+b\cdot\nabla u_\varepsilon+\mathcal L_tu_\varepsilon
 -\varepsilon\Delta u_\varepsilon=f,\qquad u_\varepsilon(0)=u_0.
\]
Then, as $\varepsilon\downarrow0$,
\begin{equation}\label{eq:strong-intro}
 u_\varepsilon\longrightarrow u\quad\text{in }C([0,T];L^2)\cap L^2(0,T;\Hs),
 \qquad
 \varepsilon\int_0^T\|\nabla u_\varepsilon\|_2^2\dt\longrightarrow0.
\end{equation}
\end{theorem}

\begin{theorem}[Weak Harnack inequality]\label{thm:main-wh}
Let $u$ be a local variational supersolution in $\C_R(z_0)$ with $f\in L^\infty(\C_R)$. Suppose that $u\geq0$ there and $T_R^-(u)<\infty$. Then
\begin{equation}\label{eq:wh}
 \fint_{P_R(z_0)}u\dx\dt
 \leq C\left(\essinf_{F_R(z_0)}u+R^\alpha\|f_-\|_{L^\infty(\C_R)}+T_R^-(u)\right).
\end{equation}
Here $C$ is structural. If $u$ is nonnegative on the full spatial slab, then $T_R^-(u)=0$.
\end{theorem}

Set $Q_R(t_*,x_*)=(t_*-R^\alpha,t_*)\times B_R(x_*)$, write $I_R=(t_*-R^\alpha,t_*)$, and use
\[
 d_\alpha((t,x),(\tau,y))=|x-y|+|t-\tau|^{1/\alpha},\qquad
 U_2=R^{-n/2}\|u\|_{L^\infty(I_R;L^2(\R^n))}.
\]
The next result concerns local solutions with global spatial energy, a class that allows time-dependent exterior values.

\begin{theorem}[Dimension threshold for local regularity]\label{thm:threshold}
Suppose \eqref{eq:lower}, \eqref{eq:row} and \eqref{eq:drift} hold.
\begin{enumerate}
\item If $n<2\alpha$, every $u\in\X(I_R)$ solving \eqref{eq:pde} in $Q_R$ with $f\in L^\infty(Q_R)$ has a representative satisfying
\begin{equation}\label{eq:lowholder}
 \|u\|_{L^\infty(Q_{R/2})}
 +\sup_{\substack{z,\zeta\in Q_{R/4}\\z\ne\zeta}}
 \frac{|u(z)-u(\zeta)|}{(d_\alpha(z,\zeta)/R)^\gamma}
 \leq C\big(U_2+R^\alpha\|f\|_\infty\big)
\end{equation}
for structural $C$ and $\gamma\in(0,1)$.
\item If $n\geq2\alpha$, there is a time-independent kernel with a density, equal to $|x-y|^{-n-\alpha}$ plus a nonnegative perturbation of row mass at most one, and a nonnegative $u\in\X((-1,0))$ solving the equation in $Q_1$ with $b=f=0$, such that
\begin{equation}\label{eq:counter}
 \Theta(u;\cdot,1/2,1)\in L^\infty(-1,0),\qquad
 \esssup_{Q_{1/4}}u=\infty .
\end{equation}
In fact $u$ is essentially unbounded in every neighborhood of an interior point.
\end{enumerate}
\end{theorem}

The threshold concerns the implication from global spatial energy to regularity for an equation imposed only locally. For the homogeneous Cauchy problem, dissipation gives smoothing in every dimension. With a local bound, one exterior tail suffices for continuity even at the time-integrability endpoint.

\begin{theorem}[Continuity with an integrable tail]\label{thm:main-holder}
Let $u\in\X(I_R)$ solve \eqref{eq:pde} in $Q_R$ with $f\in L^\infty(Q_R)$ and $U=\|u\|_{L^\infty(Q_R)}$ finite. Write $\Theta(t)=\Theta(u;t,R/2,R)$ and assume $\Theta\in L^1(I_R)$. Then $u$ has a continuous representative in $Q_{R/4}$ with a modulus obtained by interpolating the oscillation bounds in \eqref{eq:envelope} as in Section~\ref{sec:holder}. If for some $1<q<\infty$,
\[
 A_q=R^\alpha\left(\fint_{I_R}\Theta(t)^q\dt\right)^{1/q}<\infty,
\]
there are $\gamma\in(0,1)$ and $C$ depending only on the structural parameters and $q$ such that
\begin{equation}\label{eq:holder}
 |u(z)-u(\zeta)|\leq C\left(U+A_q+R^\alpha\|f\|_\infty\right)
 \left(\frac{d_\alpha(z,\zeta)}R\right)^\gamma,
 \qquad z,\zeta\in Q_{R/4}.
\end{equation}
\end{theorem}

Sections~\ref{sec:variational} and~\ref{sec:global} give the energy theory used in Section~\ref{sec:pulses}. Sections~\ref{sec:local} and~\ref{sec:wh} establish the local estimates. Section~\ref{sec:holder} proves the continuity results and constructs the counterexample. Section~\ref{sec:full} completes the criterion, and Section~\ref{sec:examples} tests its quantitative content on explicit kernels.

\section{Energy solutions and nonlinear testing}\label{sec:variational}

\subsection{Energy forms and the transport operator}

\begin{lemma}[The upper form estimate]\label{lem:upper}
Symmetry and \eqref{eq:row} imply \eqref{eq:upper}, including for singular jump measures.
\end{lemma}
\begin{proof}
Let $\ell=2^j$, $j\in\mathbb Z$. For $\ell\leq|x-y|<2\ell$, insert $v(z)$ in the difference and average over $z\in B_\ell(x)$. Since $B_\ell(x)\subset B_{3\ell}(y)$,
\[
 |v(x)-v(y)|^2\leq C\big(A_\ell(x)+A_\ell(y)\big),\qquad
 A_\ell(x)=\ell^{-n}\int_{B_{3\ell}(x)}|v(x)-v(z)|^2\dd z .
\]
By symmetry and \eqref{eq:row}, the contribution of these pairs is at most
$C\Lambda\ell^{-\alpha}\int A_\ell(x)\dx$. Sum over $j$ and use
$\sum_{2^j>|x-z|/3}2^{-j(n+\alpha)}\leq C|x-z|^{-n-\alpha}$.
\end{proof}

Applying \eqref{eq:lower} on balls increasing to $\R^n$ and using \eqref{eq:upper}, we obtain
\begin{equation}\label{eq:global-form}
 \lambda[v]_s^2\leq\E_t(v,v)\leq C\Lambda[v]_s^2,
 \qquad |\E_t(v,w)|\leq C\Lambda[v]_s[w]_s.
\end{equation}
The last inequality follows by Cauchy--Schwarz in $L^2(\nu_t(x,\dy)\dx)$. Thus the operator defined by $\ip{\mathcal L_tv}{w}=\E_t(v,w)$ is bounded from $\Hs$ to $\Hms$.

\begin{lemma}[Half-order transport estimate]\label{lem:transport}
For $b\in L^\infty(\R^n;\R^n)$ with $\operatorname{div}b=0$, the form
\[
 \B_b(v,w)=-\int v\,b\cdot\nabla w\dx,
 \qquad v,w\in C_c^\infty(\R^n),
\]
extends continuously to $H^{1-\theta}\times H^\theta$, $0\leq\theta\leq1$, and
\begin{equation}\label{eq:transport}
 |\B_b(v,w)|\leq C\|b\|_\infty\|v\|_{H^{1-\theta}}\|w\|_{H^\theta}.
\end{equation}
In particular, it is bounded and skew-symmetric on $H^{1/2}\times H^{1/2}$.
\end{lemma}
\begin{proof}
Integration by parts yields
\[
 \B_b(v,w)=\int w\,b\cdot\nabla v\dx=-\B_b(w,v).
\]
This gives the two estimates
\[
 |\B_b(v,w)|\leq\|b\|_\infty\|v\|_{H^1}\|w\|_2,
 \qquad
 |\B_b(v,w)|\leq\|b\|_\infty\|v\|_2\|w\|_{H^1}.
\]
The two realizations of $b\cdot\nabla$, from $H^1$ to $L^2$ and from $L^2$ to $H^{-1}$, agree on $H^1$ by density of $C_c^\infty$. Interpolating these operators gives \eqref{eq:transport}, since $[H^a,H^c]_\theta=H^{(1-\theta)a+\theta c}$ \cite{BerghLofstrom1976}. Skew-symmetry extends to $H^{1/2}\times H^{1/2}$ by density.
\end{proof}

\begin{proposition}[The threshold for the energy pairing]\label{prop:threshold}
Let $0\leq\sigma<1/2$. Even for the constant field $b=e_1$, the transport form has no bounded extension to $H^\sigma(\R^n)\times H^\sigma(\R^n)$.
\end{proposition}
\begin{proof}
Choose a nonzero real-valued $\chi\in C_c^\infty(\R^n)$ and set
\[
 v_N(x)=\chi(x)\cos(Nx_1),\qquad w_N(x)=\chi(x)\sin(Nx_1).
\]
Direct differentiation and one integration by parts give
\begin{align*}
 \B_{e_1}(v_N,w_N)
 &=-\frac14\int\partial_1(\chi^2)\sin(2Nx_1)\dx
   -\frac N2\int\chi^2(1+\cos(2Nx_1))\dx\\
 &=-\frac N2\|\chi\|_2^2.
\end{align*}
The Fourier transforms of these functions are linear combinations of translates of $\widehat\chi$ by $\pm Ne_1$. The inequality
\[
 (1+|\xi\pm Ne_1|^2)^\sigma
 \leq C_\sigma(1+N^2)^\sigma(1+|\xi|^2)^\sigma
\]
therefore implies $\|v_N\|_{H^\sigma}+\|w_N\|_{H^\sigma}\leq C(1+N)^\sigma$. A bounded bilinear extension would give $N\leq C(1+N)^{2\sigma}$ for all $N$, a contradiction.
\end{proof}

Set $V=\Hs$, $H=L^2$, and $V'=\Hms$. Since $s\geq1/2$, the embedding $V\hookrightarrow H^{1/2}$ and Lemma~\ref{lem:transport} give
\begin{equation}\label{eq:transportV}
 |\B_{b(t)}(v,w)|\leq C\|b\|_\infty\|v\|_V\|w\|_V,
 \qquad \B_{b(t)}(v,v)=0.
\end{equation}
The time-dependent form $a_t(v,w)=\E_t(v,w)+\B_{b(t)}(v,w)$ is measurable and bounded. Moreover,
\begin{equation}\label{eq:garding}
 a_t(v,v)+\|v\|_2^2\geq \min(1,\lambda)\|v\|_V^2.
\end{equation}

\subsection{Construction and uniqueness}

\begin{lemma}[Time traces and the quadratic chain rule]\label{lem:time}
If $v\in L^2(0,T;V)$ and $v'\in L^2(0,T;V')$, then $v$ has a representative in $C([0,T];H)$ and
\begin{equation}\label{eq:timechain}
 \|v(t)\|_2^2-\|v(r)\|_2^2=2\int_r^t\ip{v'}{v}\dd\tau.
\end{equation}
The corresponding product formula holds for two such functions.
\end{lemma}
\begin{proof}
Reflect $v$ in time at the two endpoints, which preserves $L^2V\cap H^1V'$, and let $v_j$ be time mollifications. For any difference $z=v_j-v_k$, integrate the smooth identity starting at a time where $\|z\|_H^2$ is no larger than its time average. This gives
\[
 \sup_{[0,T]}\|z\|_H^2\leq T^{-1}\|z\|_{L^2H}^2+2\|z'\|_{L^2V'}\|z\|_{L^2V}.
\]
Thus $v_j$ converges in $C([0,T];H)$ and the integrated identity holds for all endpoints. Polarization proves the product formula. This is the energy-space trace argument of \cite{Lions1961}.
\end{proof}

\begin{proposition}[The Cauchy problem]\label{prop:existence}
For the data in Theorem~\ref{thm:main-energy}, there is exactly one variational solution in $L^2V\cap H^1V'$. It satisfies, for every $t\in[0,T]$,
\begin{equation}\label{eq:energyidentity}
 \frac12\|u(t)\|_2^2+\int_0^t\E_\tau(u,u)\dd\tau
 =\frac12\|u_0\|_2^2+\int_0^t\ip f u\dd\tau.
\end{equation}
Every distributional solution in $\X_T$ with initial datum $u_0$ is this solution.
\end{proposition}
\begin{proof}
Choose a linearly independent sequence $(\phi_j)$ in $C_c^\infty(\R^n)$ whose span is dense in $V$, hence also in $H$. Let $P_N$ be the $H$-orthogonal projection onto $V_N=\operatorname{span}(\phi_1,\ldots,\phi_N)$. The finite-dimensional system
\[
 (u_N',w)+a_t(u_N,w)=\ip f w\quad(w\in V_N),\qquad u_N(0)=P_Nu_0,
\]
has an absolutely continuous solution because its coefficients are bounded and measurable and its forcing is square integrable. Testing with $u_N$ eliminates the transport term. Young's inequality, \eqref{eq:garding}, and Gronwall's inequality give
\begin{equation}\label{eq:apriori}
 \|u_N\|_{L^\infty H}^2+\|u_N\|_{L^2V}^2
 \leq C_T\bigl(\|u_0\|_2^2+\|f\|_{L^2V'}^2\bigr).
\end{equation}
The constant $C_T$ is independent of $N$ and $\|b\|_\infty$.

Along a subsequence, $u_N\rightharpoonup u$ in $L^2V$ and $u_N\stackrel{*}{\rightharpoonup}u$ in $L^\infty H$. Testing against $\chi(t)\phi_j$ for fixed $j$ and using density gives
\[
 \partial_tu+A_tu=f\quad\text{in }\mathcal D'(0,T;V'),
 \qquad\ip{A_tv}w=a_t(v,w).
\]
Boundedness of $a_t$ gives $u'=f-A_tu\in L^2V'$. Lemma~\ref{lem:time} then gives a continuous $H$ trace. Keeping the initial boundary term in the Galerkin equations yields $u(0)=u_0$. Pairing the limit equation with $u$ and using skew-symmetry proves \eqref{eq:energyidentity}.

If a function in $\X_T$ satisfies the distributional equation, boundedness of $A_t$ implies $u'=f-A_tu\in L^2V'$. Density extends the equation to all $V$ tests and identifies its trace. The difference of two solutions satisfies \eqref{eq:energyidentity} with zero data. Both terms on its left are nonnegative, so the difference vanishes.
\end{proof}

\subsection{Renormalized transport and convex tests}

\begin{lemma}[Composition and localized chain rules]\label{lem:composition}
Let $0<s<1$. A Lipschitz function $\beta$ with $\beta(0)=0$ maps $H^s$ continuously into $H^s$. Multiplication by a bounded Lipschitz function is continuous on $H^s$. If, in addition, $s\geq1/2$, $v\in\Hs$, $\eta\in W_c^{1,\infty}$, and $\beta$ is Lipschitz without a restriction on $\beta(0)$, then
\begin{equation}\label{eq:renormalized}
 \B_b(v,\beta(v)\eta^2)=-\int\Gamma(v)b\cdot\nabla(\eta^2)\dx,
 \qquad \Gamma'=\beta.
\end{equation}
For a global test with $\beta(0)=0$ one has $\B_b(v,\beta(v))=0$.
\end{lemma}
\begin{proof}
Let $v_j\to v$ in $H^s$. From any subsequence we may extract one with $v_j\to v$ almost everywhere and $\sum_j\|v_j-v\|_{H^s}<\infty$. Its increments $v_j(x)-v_j(y)$ then have a common majorant in $L^2(|x-y|^{-n-2s}\dx\dy)$. The Lipschitz bound for $\beta$ and dominated convergence give convergence of the increments of $\beta(v_j)$ in this space. The same bound gives $\|\beta(v_j)-\beta(v)\|_2\leq \operatorname{Lip}(\beta)\|v_j-v\|_2$. The subsequence criterion proves continuity on $H^s$. For multiplication, expand
\[
 \eta(x)v(x)-\eta(y)v(y)=\eta(x)(v(x)-v(y))+v(y)(\eta(x)-\eta(y))
\]
and estimate the second summand using the Lipschitz bound on $|x-y|<1$ and boundedness of $\eta$ on $|x-y|\geq1$.

Approximate $v$ strongly in $H^s$ by smooth compactly supported $v_j$. For $v_j$, the ordinary chain rule and $\operatorname{div}b=0$ give \eqref{eq:renormalized}. The left side passes to the limit by Lemma~\ref{lem:transport} and the preceding composition result, applied after subtracting $\beta(0)$. The right side converges in $L^1$ on the cutoff support because $\Gamma$ has at most quadratic growth and $v_j\to v$ locally in $L^2$. For a global test, the same approximation gives $\B_b(v_j,\beta(v_j))=0$ and hence the claimed identity.
\end{proof}

\begin{lemma}[Chain rule with an absolutely continuous shift]\label{lem:ACchain}
Let $J$ be a compact interval in the local time domain, let $\eta\in W_c^{1,\infty}(D)$, and suppose that $u\in L^2(J;H^s_{\rm loc}(D))$ and $\chi u\in L^2(J;V)\cap H^1(J;V')$ for every smooth cutoff $\chi$ supported in $D$. Let $h\in W^{1,1}(J)$ and let $\Gamma\in C^1(\R)$ have a globally Lipschitz derivative. Then
\[
 t\longmapsto\int\Gamma(u(t,x)+h(t))\eta(x)^2\dx
\]
is absolutely continuous, and
\begin{equation}\label{eq:convexchain}
 \frac{\dd}{\dt}\int\Gamma(u+h)\eta^2\dx
 =\ip{\partial_tu}{\Gamma'(u+h)\eta^2}
   +h'(t)\int\Gamma'(u+h)\eta^2\dx
\end{equation}
for almost every $t\in J$. The time pairing is localized by a cutoff equal to one on $\supp\eta$.
\end{lemma}
\begin{proof}
Choose $\chi\in C_c^\infty(D)$ equal to one near $\supp\eta$, and put $U=\chi u$. Lemma~\ref{lem:time} gives $U\in C(J;H)$. Reflecting $U$ across the endpoints of $J$ and mollifying in time gives functions $U_j$ smooth in time with
\[
 U_j\to U\text{ in }L^2(J;V)\cap C(J;H),\qquad
 U_j'\to U'\text{ in }L^2(J;V').
\]
Choose smooth $h_j$ converging to $h$ in $W^{1,1}(J)$ and uniformly. A smooth Lipschitz approximation to $\Gamma'$ first proves the classical identity for these functions. Convergence of that approximation gives the identity for the stated $\Gamma$.

The functions $\Gamma'(U_j+h_j)\eta^2$ converge to $\Gamma'(U+h)\eta^2$ in $L^2(J;V)$. To see this, subtract the value at zero, use Lemma~\ref{lem:composition} after a further spatial localization of the scalar shift, and apply its dominated-subsequence argument also in time. They are uniformly bounded in $C(J;L^2)$, and
\[
 \sup_{t\in J}\left|\int\bigl(\Gamma'(U_j+h_j)-\Gamma'(U+h)\bigr)\eta^2\dx\right|
 \leq C\left(\|U_j-U\|_{C(J;H)}+\|h_j-h\|_{C(J)}\right)\to0.
\]
The two terms on the right of the regularized identity therefore converge in $L^1(J)$, the first by $V',V$ duality and the second by the uniform convergence above and $h_j'\to h'$ in $L^1(J)$. The integrals of $\Gamma(U_j+h_j)\eta^2$ converge uniformly in time. Indeed, $\Gamma'$ grows at most linearly, so the mean value theorem and Cauchy--Schwarz bound the difference by the local $L^2$ difference of the arguments times a uniformly bounded factor. Passing to the integrated identity proves \eqref{eq:convexchain} and absolute continuity.
\end{proof}

For a global function $u\in L^2(J;V)\cap H^1(J;V')$, the same proof with $h=0$ gives
\begin{equation}\label{eq:globalconvexchain}
 \frac{\dd}{\dt}\int_{\R^n}\Gamma(u)\dx
 =\ip{u'}{\Gamma'(u)}
\end{equation}
whenever $\Gamma(0)=\Gamma'(0)=0$ and $\Gamma'$ is globally Lipschitz. The bounds $|\Gamma(u)|\leq C|u|^2$ and $|\Gamma'(u)|\leq C|u|$ ensure integrability, and convergence in $C(J;H)$ gives uniform convergence of the integrals of $\Gamma$.

If $u+h\geq\varepsilon>0$ on the test support, it suffices that $\Gamma'$ be Lipschitz on $[\varepsilon,\infty)$, since it can then be extended to a Lipschitz function on $\R$. This applies to $\Gamma(r)=\log r$ and to $\Gamma(r)=r^p/p$ for $p<1$, $p\ne0$. Taking $\Gamma(r)=r_+^2/2$ and $h=-k$ gives
\begin{equation}\label{eq:movingchain}
 \ip{u'}{(u-k)_+\eta^2}=
 \frac12\frac{\dd}{\dt}\int (u-k)_+^2\eta^2\dx
 +k'(t)\int(u-k)_+\eta^2\dx,
 \qquad k\in W^{1,1}(J).
\end{equation}
Thus $k'\in L^1(J)$ suffices for testing the equation for $u$ at a moving level. A spatially constant shift cancels from the nonlocal differences and, by $\operatorname{div}b=0$, from the transport term.

\section{Strong approximation and positive-time smoothing}\label{sec:global}

\subsection{Strong vanishing-viscosity convergence}

\begin{proposition}\label{prop:viscosity}
The convergence in \eqref{eq:strong-intro} holds for the entire family as $\varepsilon\downarrow0$.
\end{proposition}
\begin{proof}
For fixed $\varepsilon>0$, use the form
\[
 a_t^\varepsilon(v,w)=a_t(v,w)+\varepsilon\int\nabla v\cdot\nabla w\dx
 \quad\text{on }H^1(\R^n).
\]
The construction of Proposition~\ref{prop:existence} applies on this space. Its energy identity is
\begin{equation}\label{eq:viscenergy}
 \frac12\|u_\varepsilon(t)\|_2^2+
 \int_0^t\E_\tau(u_\varepsilon,u_\varepsilon)\dd\tau+
 \varepsilon\int_0^t\|\nabla u_\varepsilon\|_2^2\dd\tau
 =\frac12\|u_0\|_2^2+\int_0^t\ip f{u_\varepsilon}\dd\tau.
\end{equation}
Consequently $u_\varepsilon$ is bounded in $L^\infty H\cap L^2V$ and $\sqrt\varepsilon\nabla u_\varepsilon$ is bounded in $L^2$. Moreover,
\[
 \|\varepsilon\Delta u_\varepsilon\|_{L^2H^{-1}}\leq
 \varepsilon\|\nabla u_\varepsilon\|_{L^2}=O(\sqrt\varepsilon).
\]
The equation gives a uniform bound for $u_\varepsilon'$ in $L^2H^{-1}$. Pairing with a countable dense set in $H^1$ and applying the scalar Arzel\`a--Ascoli theorem gives convergence along a subsequence in $C([0,T];H_{\rm weak})$. Weak convergence in $L^2V$ and the preceding bound on the viscous term identify the limit equation. Proposition~\ref{prop:existence} identifies its solution as $u$, so these weak convergences hold for the full family.

At $t=T$, weak convergence in $L^2V$ gives convergence of the forcing integral in \eqref{eq:viscenergy}. The terminal squared norm and the integrated form energy have lower limits at least as large as their values for $u$. By \eqref{eq:energyidentity}, those two values already account for the limit of the whole left-hand side of \eqref{eq:viscenergy}. Hence
\begin{align}
 \int_0^T\E_t(u_\varepsilon,u_\varepsilon)\dt&\longrightarrow
 \int_0^T\E_t(u,u)\dt,\label{eq:formconv}\\
 \varepsilon\int_0^T\|\nabla u_\varepsilon\|_2^2\dt&\longrightarrow0.
 \nonumber
\end{align}
Weak convergence in $L^2V$ gives $\int_0^T\E_t(u_\varepsilon,u)\dt\to\int_0^T\E_t(u,u)\dt$. Expanding the form energy of $u_\varepsilon-u$ and using \eqref{eq:formconv} and \eqref{eq:global-form}, we obtain
\begin{equation}\label{eq:strongsemi}
 \int_0^T[u_\varepsilon-u]_s^2\dt\longrightarrow0.
\end{equation}
Cauchy--Schwarz for the forms now gives convergence of $\E_t(u_\varepsilon,u_\varepsilon)$ to $\E_t(u,u)$ in $L^1(0,T)$.

The functions $t\mapsto\int_0^t\ip f{u_\varepsilon-u}\dd\tau$ converge pointwise to zero. They are uniformly equicontinuous, since their increment on $(r,t)$ is at most
\[
 \|f\|_{L^2(r,t;V')}\|u_\varepsilon-u\|_{L^2(0,T;V)}.
\]
The convergence is therefore uniform. Since the form energies converge in $L^1(0,T)$ and the total viscous dissipation tends to zero, subtraction of the two energy identities gives uniform convergence of $\|u_\varepsilon(t)\|_H^2$ to $\|u(t)\|_H^2$. The range $u([0,T])$ is compact in $H$. Approximating it by a finite net and using convergence in $C_tH_{\rm weak}$ gives
\[
 \sup_{t\in[0,T]}|(u_\varepsilon(t)-u(t),u(t))|\longrightarrow0.
\]
The polarization identity proves convergence in $C_tH$. Combining it with \eqref{eq:strongsemi} proves convergence in $L^2V$.
\end{proof}

\begin{corollary}[Stability of the viscous approximation under changes in the data]\label{cor:viscdata}
Suppose $u_0^\varepsilon\to u_0$ in $L^2$ and $f_\varepsilon\to f$ in $L^2(0,T;V')$. The corresponding solutions satisfy~\eqref{eq:strong-intro}.
\end{corollary}
\begin{proof}
Let $\widetilde u_\varepsilon$ be the viscous solution with the fixed data $u_0,f$, and put $z_\varepsilon=u_\varepsilon-\widetilde u_\varepsilon$. Testing its equation by $z_\varepsilon$, then using Young's inequality and Gronwall's inequality, gives
\begin{align*}
 &\|z_\varepsilon\|_{C([0,T];H)}^2+\|z_\varepsilon\|_{L^2(0,T;V)}^2
 +\varepsilon\|\nabla z_\varepsilon\|_{L^2((0,T)\times\R^n)}^2\\
 &\qquad\leq C_T\left(\|u_0^\varepsilon-u_0\|_2^2
 +\|f_\varepsilon-f\|_{L^2(0,T;V')}^2\right).
\end{align*}
The constant is independent of $\varepsilon$. The right-hand side tends to zero, so Proposition~\ref{prop:viscosity} and the triangle inequality give both assertions in \eqref{eq:strong-intro}.
\end{proof}

\subsection{Contractions and the evolution family}

\begin{proposition}[Comparison and contraction]\label{prop:contraction}
The homogeneous evolution preserves nonnegativity and is contractive in $L^1$, $L^2$, and $L^\infty$ on the intersections of these spaces with $L^2$. If $u_0\in L^2\cap L^\infty$ and $f\in L^2_tL^2_x\cap L^1_tL^\infty_x$, then
\begin{equation}\label{eq:max}
 \|u(t)\|_\infty\leq\|u_0\|_\infty+\int_0^t\|f(\tau)\|_\infty\dd\tau.
\end{equation}
\end{proposition}
\begin{proof}
For every increasing Lipschitz $\beta$ with $\beta(0)=0$,
\[
 \E_t(u,\beta(u))\geq0,
 \qquad \B_{b(t)}(u,\beta(u))=0.
\]
Testing the homogeneous equation for a difference $v$ with $-v_-$ proves comparison. Testing the equations for $v$ and $-v$ with $(v-M)_+$ and $(-v-M)_+$, respectively, at the level $M=\|v(0)\|_\infty$, proves $L^\infty$ contraction. For $L^1$ contraction, take
\[
 \Gamma_\delta(r)=\sqrt{r^2+\delta^2}-\delta,
 \qquad \beta_\delta(r)=r(r^2+\delta^2)^{-1/2}.
\]
The integral of $\Gamma_\delta(u)$ is finite for $u\in L^2$, since $\Gamma_\delta(r)\leq r^2/(2\delta)$. Its derivative is nonpositive by \eqref{eq:globalconvexchain}. Monotone convergence as $\delta\downarrow0$ gives $L^1$ contraction. The $L^2$ assertion is \eqref{eq:energyidentity}.

For \eqref{eq:max}, use the moving level
\[
 k_\delta(t)=\|u_0\|_\infty+\delta+\int_0^t\|f(\tau)\|_\infty\dd\tau.
\]
The forcing and level terms combine to $\int(f-k_\delta')(u-k_\delta)_+\leq0$. These integrals are finite because $k_\delta\geq\delta$ and $\|(u-k_\delta)_+\|_1\leq\delta^{-1}\|u\|_2^2$. Time regularization as in Lemma~\ref{lem:ACchain} gives the global moving-level identity. Indeed,
\[
 \bigl\|(u-k)_+-(v-k)_+\bigr\|_1
 \leq \delta^{-1}(\|u\|_2+\|v\|_2)\|u-v\|_2
\]
for $k\geq\delta$. For two levels $k,\ell\geq\delta$, the corresponding $L^1$ difference is at most $|k-\ell|\delta^{-2}\|u\|_2^2$, since the truncations agree on $\{u\leq\delta\}$. These bounds give uniform convergence in time of the integrals paired with $k_\delta'\in L^1$. The nonlocal term is nonnegative, so the initially vanishing truncation remains zero. Applying the same argument to $-u$ and letting $\delta\downarrow0$ proves \eqref{eq:max}.
\end{proof}

Let $U(t,r)$ denote the homogeneous evolution from time $r$ to time $t$. Uniqueness gives $U(t,r)U(r,q)=U(t,q)$.

\begin{lemma}[Fractional Nash inequality]\label{lem:nash}
For $g\in L^1\cap\Hs$,
\begin{equation}\label{eq:nash}
 \|g\|_2^{2+2\alpha/n}\leq C[g]_s^2\|g\|_1^{2\alpha/n}.
\end{equation}
\end{lemma}
\begin{proof}
By the Fourier characterization of $H^s$, splitting at frequency $\rho$ gives
\[
 \|g\|_2^2\leq C\rho^n\|g\|_1^2+C\rho^{-\alpha}[g]_s^2.
\]
For $g\ne0$, choose $\rho$ to equate the two terms. This gives \eqref{eq:nash} in every dimension, and the inequality is immediate for $g=0$.
\end{proof}

\begin{proposition}[Positive-time smoothing]\label{prop:smoothing}
For $0\leq r<t\leq T$,
\begin{equation}\label{eq:smoothing}
 \|U(t,r)\|_{L^1\to L^2}\leq C(t-r)^{-n/(2\alpha)},
 \qquad
 \|U(t,r)\|_{L^2\to L^\infty}\leq C(t-r)^{-n/(2\alpha)}.
\end{equation}
The constants depend on $n,s,\lambda$ and are independent of $\|b\|_\infty$.
\end{proposition}
\begin{proof}
For nonzero initial data in $L^1\cap L^2$, set $y(t)=\|u(t)\|_2^2$ and $P=\|u(r)\|_1$. Energy dissipation, $L^1$ contraction, and \eqref{eq:nash} give
\[
 y'(t)\leq-cP^{-2\alpha/n}y(t)^{1+\alpha/n}.
\]
Integration gives $y(t)\leq CP^2(t-r)^{-n/\alpha}$. Density gives the first bound.

The adjoint evolution is the backward problem with form $\E_t-\B_{b(t)}$. Time reversal converts it to a forward problem satisfying the same assumptions. Lemma~\ref{lem:time}, applied to a forward and a backward solution, proves the adjoint relation. The first estimate therefore applies to $U(t,r)^*$. For $g\in L^1\cap L^2$,
\[
 |(U(t,r)v,g)|=|(v,U(t,r)^*g)|
 \leq C(t-r)^{-n/(2\alpha)}\|v\|_2\|g\|_1.
\]
Duality proves the second estimate. In particular,
$\|u(t)\|_\infty\leq Ct^{-n/(4s)}\|u_0\|_2$.
\end{proof}

\section{Exterior pulses and recovery of the jump measure}\label{sec:pulses}

\subsection{Evolution with zero exterior values}

For a ball $D$, put $V_D=\{v\in\Hs:v=0\text{ a.e. on }D^c\}$, with pivot $L^2(D)$. Write $A_D(t)$ for the operator of $a_t$ restricted to $V_D$. For $G\in L^2(I;V_D')$, $I=(a,b_1)$, consider
\begin{equation}\label{eq:killed}
 w'+A_D(t)w=G,\qquad w(a)=0.
\end{equation}
The subspace $V_D$ is closed in $\Hs$ and dense in $L^2(D)$. Taking a total sequence in $V_D$ in Proposition~\ref{prop:existence} gives a unique solution in $L^2(I;V_D)\cap H^1(I;V_D')$ with continuous $L^2(D)$ traces. The proof of \eqref{eq:globalconvexchain} applies because Lipschitz compositions fixing zero preserve $V_D$. The tests of Proposition~\ref{prop:contraction} give positivity for nonnegative $G$ and $L^1(D)$ contraction on any subsequent interval with $G=0$. These statements hold also for the time-reversed adjoint, whose drift is the negative of the reversed drift. For $\chi\in C_c^\infty(D)$, multiplication by $\chi$ maps $\Hs$ boundedly into $V_D$. Thus
\[
 \ip{(\chi w)'}{\varphi}=\ip{w'}{\chi\varphi},\qquad \varphi\in\Hs,
\]
defines a derivative in $L^2(I;\Hms)$. In particular, for a square-integrable source the forward and time-reversed adjoint solutions satisfy Definition~\ref{def:local} in the interior, each with its own drift.

We will use the following comparison, including when the two functions have different exterior data. Let $v$ be a nonnegative supersolution with nonnegative source on a neighborhood of $\overline D$ in space, nonnegative on the whole slab. Suppose $w$ satisfies \eqref{eq:killed} with
\begin{equation}\label{eq:comparisonG}
 0\leq G(t,x)\leq \int_{D^c}v(t,y)\nu_t(x,\dy),\qquad G\in L^2(I\times D).
\end{equation}
Then $w\leq v$. To see this, write $v=v_*+c(t)$ as in Definition~\ref{def:local}. Since $v\geq0$ on the whole slab and $v_*(t)\in L^2(\R^n)$, we have $c(t)\geq0$ for almost every $t$. Put $r=w-v$ and $q=r_+$. At such times $q$ and $r_--c(t)$ are Lipschitz functions of $w-v_*$ that vanish at zero, so both belong to $\Hs$. Moreover, $q\in V_D$. Disjointness of the two parts and symmetry give
\[
 -\E_t(r_-,q)=\int_D q(x)\int_{\R^n}r_-(y)\nu_t(x,\dy)\dx<\infty.
\]
Indeed, the constant drops out of the increments of $r_-$, and Cauchy--Schwarz and \eqref{eq:upper} bound the integral of the product of increments. As $r_-=v$ on $D^c$, it follows that
\begin{equation}\label{eq:boundarycredit}
 \E_t(w-v,q)\geq \E_t(q,q)
 +\int_D q(x)\int_{D^c}v(t,y)\nu_t(x,\dy)\dx.
\end{equation}
The second term absorbs $(G,q)$. The drift term vanishes by Lemma~\ref{lem:composition} applied to $w-v_*$ with $\beta(z)=(z-c(t))_+$. Subtraction and testing give
$\tfrac12(\|q\|_2^2)'+\E_t(q,q)\leq0$.

For clarity, the time pairing in this argument is the difference of a $V_D'$ pairing and a localized $V'$ pairing. Mollify $w$ and $\chi v$ in time with the same nonnegative mollifier on interior intervals, where $0\leq\chi\leq1$ is one near $\overline D$ and supported in the larger spatial domain. The positive part of their difference still belongs to $V_D$ and converges to $q$ in $L^2V_D$ by Lemma~\ref{lem:composition}. The derivatives converge in the respective dual spaces. Thus the classical identity for the positive part passes to the limit. No trace of $v$ at $a$ is needed, since
\[
 \|q(t)\|_{L^2(D)}\leq\|w(t)\|_{L^2(D)}\longrightarrow0
 \qquad(t\downarrow a).
\]
When initial traces exist, the same proof compares two equations if the source of $w$ is bounded above by that of $v$ in $D$ and the data are ordered.

\subsection{The short-time limit}

Let $D=B_{4R}(x_0)$, $I\times D=\C_R(z_0)$ and take $g,\tau,h$ as in \eqref{eq:pulsedata}. Define
\[
 G_g(t,x)=\int_{D^c}g(y)\nu_t(x,\dy),\qquad x\in D.
\]
This function is bounded by \eqref{eq:row} and the separation of the support. Let $w_h$ solve \eqref{eq:killed} with $G=h^{-1}\one_{(\tau,\tau+h)}G_g$ and set
\[
 u_h=w_h+h^{-1}\one_{(\tau,\tau+h)}g.
\]
Then $u_h\geq0$ and $u_h\in\X(I)$ for each $h$. The exterior term has zero time derivative and zero transport contribution when tested in $D$. Its spatial form contribution cancels the right side of \eqref{eq:killed}, since $\E_t(g,\phi)=-(G_g,\phi)_{L^2(D)}$ for $\phi\in V_D$. Thus $u_h$ solves the homogeneous equation in the open cylinder. The spatial smoothness of $g$ keeps the pulses in the energy class even when $s\geq1/2$.

\begin{lemma}\label{lem:pulse}
At every right $L^2(D)$ Lebesgue point $\tau$ of $G_g$,
\begin{equation}\label{eq:pulselimit}
 w_h(\tau+h)\longrightarrow G_g(\tau)\quad\text{strongly in }L^2(D).
\end{equation}
\end{lemma}
\begin{proof}
The solution vanishes up to $\tau$. Testing by $w_h$ and differentiating $(\|w_h\|_2^2+\delta^2)^{1/2}$ before sending $\delta$ to zero gives
\[
 \sup_{\tau\leq t\leq\tau+h}\|w_h(t)\|_2
 \leq \fint_\tau^{\tau+h}\|G_g(t)\|_2\dt=:B_h,\qquad
 \int_\tau^{\tau+h}\E_t(w_h,w_h)\dt\leq B_h^2.
\]
For $\phi\in C_c^\infty(D)$, integrate the equation against $\phi$ and use Cauchy--Schwarz in the jump form, \eqref{eq:upper} and integration by parts in the transport term. This gives
\[
 \begin{aligned}
 &\left|(w_h(\tau+h),\phi)-\fint_\tau^{\tau+h}(G_g(t),\phi)\dt\right|\\
 &\qquad\leq C h^{1/2}B_h[\phi]_s
       +h B_h\|b\|_{L^\infty(I\times D)}\|\nabla\phi\|_2 .
 \end{aligned}
\]
The bounds on $B_h$ near the Lebesgue point and density of these tests imply weak convergence in $L^2(D)$. Since $B_h\to\|G_g(\tau)\|_2$, the upper bound on the norms gives strong convergence.
\end{proof}

\begin{proposition}[Local recovery]\label{prop:recovery}
If \eqref{eq:pulsetest} holds with constant $P$ in one cylinder, then for almost every $(\tau,x)$ in $H_R$ one has, as measures on $\R^n\setminus\overline D$,
\begin{equation}\label{eq:measuredomination}
 \nu_\tau(x,\dy)\ \leq\ \frac{P}{|B_R|}\int_D\nu_\tau(z,\dy)\dd z
 =\frac{P}{|B_R|}\nu_\tau(y,D)\dy .
\end{equation}
\end{proposition}
\begin{proof}
After $\tau+h$, the $L^1(D)$ norm cannot increase. The future average is therefore at most $|B_R|^{-1}\int_D w_h(\tau+h)$. By continuity into $L^2(D)$ the upper bound from \eqref{eq:pulsetest} holds on $B_R(x_0)$ also at the pulse endpoint. Lemma~\ref{lem:pulse} and closedness of the order cone give
\[
 G_g(\tau,x)\leq P|B_R|^{-1}\int_D G_g(\tau,z)\dd z
\]
for almost every $(\tau,x)\in H_R$. Use a countable family of nonnegative smooth tests uniformly dense on compact exhaustions of the open exterior, with supports in slightly larger compact subsets. The row bound gives local finiteness there. Outside one null set we obtain domination on all nonnegative continuous compactly supported tests, hence on Borel sets. Symmetry gives the equality in \eqref{eq:measuredomination}.
\end{proof}

\begin{proof}[Proof of the lower bounds in Theorem~\ref{thm:criterion}]
The pulse solutions belong to the class in \eqref{eq:homH}, so $\mathsf P(L)\leq\mathsf H(L)$. Suppose $P=\mathsf P(L)<\infty$. Use Proposition~\ref{prop:recovery} on cylinders with rational centers and rational $R<L$. Their sets $H_R\times(\R^n\setminus\overline D)$ cover the off-diagonal triples $(t,x,y)$. Hence $\dt\dx\,\nu_t(x,\dy)$ is absolutely continuous there. The Radon--Nikodym theorem gives a jointly measurable density, which represents the kernel for almost every $(t,x)$ by disintegration, first on countably many separated rectangles. We take a symmetric version.

For almost every triple, simultaneously for all these cylinders containing $(t,x)$ in $H_R$ and $y$ in the open exterior,
\[
 K(t;x,y)\leq 4^n P\fint_{B_{4R}(x_0)}K(t;z,y)\dd z .
\]
For any $r\leq\min(4L,|x-y|/4)$ approximate $B_r(x)$ from within by such balls with centers tending to $x$ and $4R\uparrow r$. Choose rational time centers so that $t$ belongs to the past window. The integrals converge by local integrability away from $y$, which follows from symmetry and \eqref{eq:row}. This gives \eqref{eq:ujs} with constant $4^n P$. The argument only uses the available cylinders, explaining the time restriction on finite slabs.
\end{proof}

\section{Localized energy and boundedness}\label{sec:local}

\subsection{Cutoffs and local solution spaces}

\begin{lemma}[Cutoff bounds]\label{lem:cutoffs}
Assumption \eqref{eq:row} implies
\begin{equation}\label{eq:moment}
 \esssup_x\int_{|x-y|<r}|x-y|^2\nu_t(x,\dy)
 \leq\frac{2\Lambda}{2-\alpha}r^{2-\alpha}.
\end{equation}
If $0\leq\eta\leq1$ and $\operatorname{Lip}(\eta)\leq L$, then
\begin{equation}\label{eq:cutoff}
 G_\eta(t,x):=\int(\eta(x)-\eta(y))^2\nu_t(x,\dy)
 \leq C\Lambda L^\alpha.
\end{equation}
\end{lemma}
\begin{proof}
Layer integration and \eqref{eq:row} give
\[
 \int_{|x-y|<r}|x-y|^2\nu_t(x,\dy)
 =\int_0^r2\rho\int_{\rho<|x-y|<r}\nu_t(x,\dy)\dd\rho
 \leq2\Lambda\int_0^r\rho^{1-\alpha}\dd\rho.
\]
For \eqref{eq:cutoff}, split at $L^{-1}$, using the Lipschitz bound in the inner region and $|\eta(x)-\eta(y)|\leq1$ in the outer region. Constant cutoffs follow directly.
\end{proof}

\begin{definition}[Local variational inequalities]\label{def:local}
Let $I$ be a finite open interval and $D$ an open set. Let $f\in L^2_{\rm loc}(I\times D)$. A function $u=w+c(t)$, where $w\in\X(I)$ and $c\in H^1_{\rm loc}(I)$ is spatially constant, is a local variational supersolution on $I\times D$ if, for each $\chi\in C_c^\infty(D)$, one has $\chi u\in H^1_{\rm loc}(I;\Hms)$ and
\begin{equation}\label{eq:localineq}
 \ip{\partial_tu}\phi+\B_{b(t)}(u,\phi)+\E_t(u,\phi)\geq\int f\phi\dx
\end{equation}
for almost every $t$ and all nonnegative $\phi\in\Hs$ compactly supported in $D$. Here $\E_t(u,\phi)=\E_t(w,\phi)$ and $\B_{b(t)}(u,\phi)=\B_{b(t)}(w,\phi)$. The time pairing includes $c'(t)$ and is defined using a cutoff equal to one near $\supp\phi$. These expressions are independent of the representation of $u$. The reversed inequality defines a subsolution, and equality defines a solution.
\end{definition}

If $u\in\X(I)$ satisfies the distributional equation on $I\times D$ with $f\in L^2_{\rm loc}(I\times D)$, then \eqref{eq:global-form} and \eqref{eq:transportV} give $\partial_t(\chi u)\in L^2_{\rm loc}(I;\Hms)$ for every such cutoff. Density of smooth tests gives \eqref{eq:localineq} with equality. Adding $c\in H^1_{\rm loc}(I)$ preserves this regularity and replaces $f$ by $f+c'$. For levels with only an $L^1$ time derivative, Lemma~\ref{lem:ACchain} applies to the original equation.

\begin{lemma}[Local parabolic Sobolev inequality]\label{lem:sobolev}
Put $\kappa=1+\alpha/n$. For a ball $B_R$ and an interval $J$, write $\|\cdot\|_2$ for the spatial norm on $L^2(B_R)$. Then
\begin{equation}\label{eq:psob}
 \int_J\int_{B_R}|w|^{2\kappa}\dx\dt
 \leq C\left(\esssup_{t\in J}\|w(t)\|_2^2\right)^{\alpha/n}
 \int_J\left([w(t)]_{s,B_R}^2+R^{-\alpha}\|w(t)\|_2^2\right)\dt.
\end{equation}
\end{lemma}
\begin{proof}
On $\R^n$, apply the homogeneous Sobolev inequality at the order $\sigma=s/\kappa<n/2$, followed by Fourier interpolation between orders $0$ and $s$. Since $2n/(n-2\sigma)=2\kappa$, this gives
\[
 \|w\|_{2\kappa}^{2\kappa}\leq C[w]_s^2\|w\|_2^{2\kappa-2}.
\]
On the unit ball, reflection across the sphere in a boundary annulus followed by multiplication by a fixed cutoff gives an extension bounded in both $L^2$ and $H^s$. The reflection is bi-Lipschitz on the annulus. Scaling to $B_R$ replaces $[w]_s^2$ on the right by $[w]_{s,B_R}^2+R^{-\alpha}\|w\|_{L^2(B_R)}^2$. See \cite{DiNezzaPalatucciValdinoci2012} for the fractional Sobolev and extension theorems. Integrating in time proves \eqref{eq:psob}, including the case $n\leq2s$.
\end{proof}

\subsection{Truncation inequalities}

For a bounded domain $D$ and a Lipschitz cutoff $0\leq\eta\leq1$ compactly supported in $D$, set
\[
 \Theta_{D,k}^{\pm}(t,x)=\int_{D^c}(u(t,y)-k(t))_\pm \nu_t(x,\dy).
\]

\begin{proposition}[Local truncation inequality]\label{prop:caccioppoli}
For a subsolution $u$ and an absolutely continuous level $k$, put $w=(u-k(t))_+$. Then
\begin{align}
 &\frac12\frac{\dd}{\dt}\int w^2\eta^2\dx+
 \E_{t,D}(w\eta,w\eta)+\int_D w\eta^2\Theta_{D,k}^-\dx\nonumber\\
 &\quad\leq\frac12\int_Dw^2G_\eta\dx
 +\int_Dw^2\eta|b\cdot\nabla\eta|\dx
 +\int_D(f_+-k')w\eta^2\dx
 +\int_Dw\eta^2\Theta_{D,k}^+\dx.\label{eq:trunc}
\end{align}
The inequality holds after integration against nonnegative time cutoffs. Applying it to $-u$ gives the lower truncation inequality for supersolutions.
\end{proposition}
\begin{proof}
The admissibility of $w\eta^2$ follows from Lemma~\ref{lem:composition}, local time regularity, and \eqref{eq:movingchain}. The transport term is exactly
\[
 \B_{b(t)}(u,w\eta^2)=-\int w^2\eta b\cdot\nabla\eta\dx.
\]
For the interior form, monotonicity of the truncation and the identity
\begin{align*}
 &(w(x)-w(y))(w(x)\eta(x)^2-w(y)\eta(y)^2)\\
 &\qquad=(w(x)\eta(x)-w(y)\eta(y))^2
 -w(x)w(y)(\eta(x)-\eta(y))^2
\end{align*}
give a lower bound $\E_{t,D}(w\eta,w\eta)-\tfrac12\int_Dw^2G_\eta$. For the cross interaction, $w(x)>0$ implies
\[
 (u(x)-u(y))w(x)=w(x)^2+w(x)(k-u(y))_+-w(x)(u(y)-k)_+.
\]
Discard the nonnegative term $w(x)^2$. By symmetry, the two cross integrals in $\E_t$ agree and cancel its factor $1/2$. This proves \eqref{eq:trunc}.

All separated cross terms are finite before any tail supremum is taken. Indeed, if $A=\supp\eta$ and $d=\dist(A,D^c)>0$, Cauchy--Schwarz for $\nu_t(x,\dy)\dx$, symmetry, and \eqref{eq:row} give
\[
 \int_A\int_{D^c}|w(x)u(y)|\nu_t(x,\dy)\dx
 \leq C d^{-\alpha}\|w\|_{L^2(A)}\|u\|_2.
\]
For a spatially constant shift $u=u_*+c(t)$, apply this estimate to $u_*\in\X(I)$ and use the row bound and the local boundedness in time of $c$. The terms involving $|k|$ are also finite by the row bound. The time integrals are finite by the energy bounds and boundedness of $k$ on compact intervals.
\end{proof}

\subsection{A separated-tail local bound}

On $Q_R=(t_*-R^\alpha,t_*)\times B_R(x_*)$, define
\begin{equation}\label{eq:multitail}
 \D_R^+(u)=\esssup_{t\in(t_*-R^\alpha,t_*)}
 \sup_{R/2\leq r<\rho\leq R}
 (\rho-r)^\alpha\Theta(u_+;t,r,\rho).
\end{equation}
The inner supremum is measurable in time. For fixed radii this follows by testing level sets of the integral in \eqref{eq:theta} for positive spatial measure. For arbitrary $r<\rho$ take rational $r'\downarrow r$ and $\rho'\uparrow\rho$ with $r'<\rho'$. The tail can only increase on replacing $(r,\rho)$ by $(r',\rho')$, while the gap factor tends to $(\rho-r)^\alpha$. Thus rational pairs suffice.
By \eqref{eq:boundedtail}, $\D_R^+(u)\leq\Lambda\|u\|_{L^\infty((t_*-R^\alpha,t_*)\times\R^n)}$ whenever $u$ is bounded on the full spatial slab.

\begin{proposition}[Local boundedness with separated tails]\label{prop:localbound}
For a subsolution in $Q_R$,
\begin{equation}\label{eq:localbound}
 \esssup_{Q_{R/2}}u_+
 \leq C\left[
 \left(\fint_{Q_R}u_+^2\right)^{1/2}+R^\alpha\|f_+\|_\infty+\D_R^+(u)
 \right]
\end{equation}
whenever the quantities on the right are finite.
\end{proposition}
\begin{proof}
Subtract $\|f_+\|_\infty(t-t_*+R^\alpha)$ from $u$. The shifted subsolution has nonpositive source, and its positive part and positive tail can only decrease. Rescale to $R=1$, $t_*=0$ and continue to write $u$ for the shifted function. Set $D=\D_1^+(u)$, $B=\|b\|_{L^\infty(Q_1)}$, and
\[
 r_j=\tfrac12+2^{-j-2},\quad Q_j=(-r_j^\alpha,0)\times B_{r_j},\quad
 k_j=k(1-2^{-j-1}),\quad w_j=(u-k_j)_+.
\]
Choose a spatial cutoff $\eta_j$ equal to one on $B_{r_{j+1}}$, supported in $B_{(r_j+r_{j+1})/2}$, with $|\nabla\eta_j|\leq C2^j$. Split the form at $B_{r_j}$. Choose a time cutoff that vanishes at $-r_j^\alpha$, equals one on $(-r_{j+1}^\alpha,0)$, and has derivative bounded by $C2^{\alpha j}$. Define
\[
 A_{-1}=\int_{(-1,0)\times B_1}u_+^2,\qquad A_j=\int_{Q_j}w_j^2\quad(j\geq0).
\]
For every $j\geq0$, including $j=0$ with $A_{-1}$ as defined above,
\begin{equation}\label{eq:levelmeasure}
 |\{w_j>0\}\cap Q_j|\leq C2^{2j}k^{-2}A_{j-1},
 \qquad \int_{Q_j}w_j\leq C2^jk^{-1}A_{j-1}.
\end{equation}
The first estimate follows from the gap between consecutive levels (from $0$ to $k_0$ when $j=0$). Cauchy--Schwarz and $A_j\leq A_{j-1}$ give the second.

For $x\in\supp\eta_j$, the exterior integral in \eqref{eq:trunc} is bounded by $C2^{\alpha j}D$. The cutoff estimates, \eqref{eq:levelmeasure}, and $\alpha\geq1$ therefore give
\begin{align}
 S_j&:=\esssup_{t\in(-r_{j+1}^\alpha,0)}\int w_j^2\eta_j^2
 +\int_{-r_{j+1}^\alpha}^0\E_{t,B_{r_j}}(w_j\eta_j,w_j\eta_j)\dt\nonumber\\
 &\leq C2^{(\alpha+1)j}(1+B+D/k)A_{j-1}.\label{eq:DG-S}
\end{align}
The Sobolev estimate \eqref{eq:psob} applied on this inner time interval yields
$\int_{Q_{j+1}}w_j^{2\kappa}\leq CS_j^\kappa$. Since $w_j\geq k2^{-j-2}$ on $\{w_{j+1}>0\}$,
\begin{equation}\label{eq:DGrec}
 A_{j+1}\leq C2^{Nj}k^{-2(\kappa-1)}(1+B+D/k)^\kappa A_{j-1}^\kappa
 \quad(j\geq0).
\end{equation}
Here one may take $N=(\alpha+3)\kappa-2$. In later estimates $N$ denotes a finite structural exponent that may increase from line to line. Set $Y_j=A_j/k^2$ and $Z_m=\max(Y_{2m-1},Y_{2m})$. Applying \eqref{eq:DGrec} separately to the even and odd indices gives
$Z_{m+1}\leq C_1 C_2^m Z_m^\kappa$. Lemma~\ref{lem:iteration} applies if
$k=C_*(A_{-1}^{1/2}+D)>0$ with $C_*$ sufficiently large in terms of $B$ and the structural constants. Thus $A_j\to0$. If $A_{-1}=0$, the shifted function is already nonpositive on $Q_1$. Restoring the scale and source proves \eqref{eq:localbound}.
\end{proof}

\subsection{Local boundedness below the dimension threshold}

We will use the following consequence of symmetry and \eqref{eq:row}. If $\dist(A,B)\geq d>0$, then
\begin{equation}\label{eq:schur}
 \left\|\one_A\int_B |h(y)|\,\nu_t(\,\cdot\,,\dy)\right\|_2
 \leq \Lambda d^{-\alpha}\|\one_B h\|_2.
\end{equation}
Indeed, apply Cauchy--Schwarz in each row, integrate in $x$, and apply the row bound a second time after interchanging the variables.

\begin{proposition}\label{prop:lowbound}
For $n<2\alpha$, a local subsolution $u\in\X(I_R)$ in $Q_R$ satisfies
\[
 \esssup_{Q_{R/2}}u_+\leq C\left(
 R^{-n/2}\|u_+\|_{L^\infty(I_R;L^2(\R^n))}
 +R^\alpha\|f_+\|_\infty\right).
\]
\end{proposition}
\begin{proof}
Normalize to $Q_1$, absorb $f_+$ by the affine shift of Proposition~\ref{prop:localbound}, and denote the original $L^\infty_tL^2_x$ norm of the positive part by $B$. The shifted positive part is still bounded by the original one. Choose a finite $p>4$ with $H^s(B_1)\hookrightarrow L^p(B_1)$. This is possible precisely in the stated range, since for $n>\alpha$ the upper Sobolev exponent is $2n/(n-\alpha)$. Set $\sigma=1-2/p>1/2$.

Use $Q_j=I_j\times D_j$, $k_j,w_j,\eta_j,A_j$ as in the preceding iteration and put
\[
 E_j(t)=D_j\cap\{u(t)>k_j\},\qquad
 Y_j=\int_{I_j}|E_j(t)|^\sigma\dt .
\]
Let $\chi_j$ be the time cutoff there. Define
\[
 S_j=\esssup_{I_j}\|\chi_j\eta_j w_j\|_2^2+
 \int_{I_j}\|\chi_j\eta_j w_j\|_{H^s(D_j)}^2\dt.
\]
Testing \eqref{eq:trunc} with $\chi_j^2$, the cutoff, drift and time derivative terms are bounded by $C2^{Nj}A_j$. The local form controls the seminorm in $S_j$ and the remaining squared $L^2$ integral is at most $A_j$. On $\supp\eta_j$ the exterior source has $L^\infty_tL^2_x$ norm at most $C2^{\alpha j}B$ by \eqref{eq:schur}. Its contribution is bounded by
\[
 C2^{\alpha j}B\int_{I_j}\|\chi_j\eta_j w_j\|_{L^p(D_j)}|E_j(t)|^{\sigma/2}\dt
 \leq C2^{\alpha j}B S_j^{1/2}Y_j^{1/2}.
\]
Here we used spatial H\"older, then Cauchy--Schwarz in time and the uniform Sobolev embedding on the balls $D_j$. Absorption gives
\begin{equation}\label{eq:mixed}
 S_j\leq C2^{Nj}(A_j+B^2Y_j).
\end{equation}

Write $\Delta_j=k_{j+1}-k_j=k2^{-j-2}$ and $m(t)=|E_{j+1}(t)|$. Since both cutoffs equal one on $Q_{j+1}$, we have
\[
 \esssup_{I_{j+1}}m\leq \Delta_j^{-2}S_j,\qquad
 \int_{I_{j+1}}m^{2/p}\dt\leq C\Delta_j^{-2}S_j .
\]
Use $m^\sigma=m^{\sigma-2/p}m^{2/p}$, with $\sigma-2/p>0$, to obtain
\[
 Y_{j+1}\leq C\Delta_j^{-4\sigma} S_j^{2\sigma},\qquad
 A_{j+1}\leq C\Delta_j^{-2\sigma} S_j^{1+\sigma}.
\]
For the second inequality integrate $\|w_j\|_{L^p(D_{j+1})}^2m^\sigma$ on $I_{j+1}$. Thus for $k\geq B>0$ the quantity $Z_j=A_j/k^2+Y_j$ satisfies
\[
 Z_{j+1}\leq C2^{Nj}(Z_j^{2\sigma}+Z_j^{1+\sigma}),\qquad
 Z_0\leq C\big((B/k)^2+(B/k)^{2\sigma}\big).
\]
Both powers exceed one. Take $k=C_*B$ so that Lemma~\ref{lem:iteration} applies as long as $Z_j\leq1$, which the same induction ensures. Then $A_j\to0$. The case $B=0$ is immediate. Undoing the shift and rescaling prove the claim.
\end{proof}

\subsection{A qualitative bound for densities}

\begin{lemma}\label{lem:initialbound}
Suppose a density satisfies, in normalized variables,
\begin{equation}\label{eq:pointwise}
 K(t;x,y)\leq C_* h^{-n-\alpha}\qquad (|x-y|\geq h,\ 0<h\leq1).
\end{equation}
A local variational subsolution with bounded source is locally bounded above.
\end{lemma}
\begin{proof}
For such $h$, \eqref{eq:row} and \eqref{eq:pointwise} give
\[
 \int_{|x-y|\geq h}|w(t,y)|K(t;x,y)\dy
 \leq (C_*\Lambda)^{1/2}h^{-n/2-\alpha}\|w(t)\|_2.
\]
For $u=w+c(t)$ on a compact time interval, put
$B_2=\esssup_t\|w(t)\|_2+\sup_t|c(t)|$. The contribution of $c$ is at most $\Lambda h^{-\alpha}|c|$. Apply the iteration of Proposition~\ref{prop:localbound} on an interior cylinder of radius at most one, scaled to unit size. The bound \eqref{eq:pointwise} persists under this scaling. At step $j$ take $h$ equal to the cutoff gap. The exterior coefficient is at most $C2^{(n/2+\alpha)j}B_2$ in the rescaled variables. Thus \eqref{eq:DG-S} and \eqref{eq:DGrec} apply with $D$ replaced by $B_2$ and larger finite exponents. Choosing $k$ a sufficiently large multiple of $A_{-1}^{1/2}+B_2$ gives the assertion. We will use only finiteness of this bound.
\end{proof}

\section{The weak Harnack inequality}\label{sec:wh}

We work first in $\C_1=(-4,1)\times B_4$, with center $(0,0)$. Set
\begin{equation}\label{eq:positive-shift}
 h(t)=\varepsilon+\int_{-4}^t
 \left(\|f_-\|_{L^\infty(\C_1)}+\Theta(u_-;\tau,3,4)\right)\dd\tau,
 \qquad v=u+h(t),\quad\varepsilon>0.
\end{equation}
The shift satisfies $h\in W^{1,1}(-4,1)$ and $v\geq\varepsilon$ on $\C_1$. Values of $u$ outside $B_4$ enter through the cross interactions. We apply Lemma~\ref{lem:ACchain} to $u$ with the shift $h$. The shift cancels in spatial differences and in the transport pairing, while its derivative compensates for the negative exterior values and the negative part of the source.

\subsection{Power inequalities and moment iteration}

\begin{lemma}[A weighted power inequality]\label{lem:poweralgebra}
Fix $p_*\in(0,1)$. There are $c_*,C_*>0$, depending only on $p_*$, such that, for $p\in(-\infty,0)\cup(0,p_*]$, $a,b>0$, and $A,B\geq0$,
\begin{align}
 &(a-b)(A^2a^{p-1}-B^2b^{p-1})\nonumber\\
 &\quad\leq-\frac{c_*}{|p|}(Aa^{p/2}-Bb^{p/2})^2
 +C_*\frac{1+|p|}{|p|}(A-B)^2(a^p+b^p).\label{eq:poweralgebra}
\end{align}
\end{lemma}
\begin{proof}
By symmetry and homogeneity, assume $b=1$ and $a=t\geq1$. Put $q=1-p>0$, $d=A-B$,
\[
 D=(t-1)(1-t^{-q}),\qquad E=(t-1)t^{-q}.
\]
For $t>1$, expansion and Young's inequality give
\begin{equation}\label{eq:powerexpand}
 (t-1)(A^2t^{-q}-B^2)
 =-B^2D+2BdE+d^2E
 \leq-\tfrac12B^2D+d^2(E+2E^2/D).
\end{equation}
Since $1-t^{-q}=q\int_1^t r^{-q-1}\dd r\geq q(t-1)t^{-q-1}$,
\[
 E\leq t^p,\qquad E^2/D\leq q^{-1}t^p.
\]
Cauchy--Schwarz applied to $t^{p/2}-1=(p/2)\int_1^t r^{p/2-1}\dd r$ gives
\[
 D\geq\frac{4q}{p^2}(t^{p/2}-1)^2.
\]
Throughout the stated range of $p$, we have $q/|p|\geq c_*:=1-p_*$ and $q\geq1-p_*$. The right-hand side of \eqref{eq:powerexpand} is therefore at most
\[
 -\frac{2c_*}{|p|}B^2(t^{p/2}-1)^2+
 \left(1+\frac{2}{1-p_*}\right)d^2t^p.
\]
The bound $(At^{p/2}-B)^2\leq2B^2(t^{p/2}-1)^2+2d^2t^p$ gives \eqref{eq:poweralgebra} after increasing $C_*$. The case $t=1$ follows by continuity.
\end{proof}

Consider cylinders $J'\times B_r\subset J\times B_\rho\subset(-4,1)\times B_3$ with radii between fixed positive bounds. Set $d=\rho-r$. Let $\delta>0$ be the distance from $J'$ to the initial endpoint of $J$ for $p<0$, or to its terminal endpoint for $p>0$.

\begin{proposition}[Power energy estimates]\label{prop:powerenergy}
Fix $0<p_*<1$ and let $p\in(-\infty,0)\cup(0,p_*]$. Let $0\leq\eta\leq1$ be a smooth cutoff equal to one on $B_r$, with support in $B_{(r+\rho)/2}$ and $|\nabla\eta|\leq C/d$. For the function in \eqref{eq:positive-shift},
\begin{align}
 &\esssup_{t\in J'}\int_{B_r}v^p\dx
 +\int_{J'}\E_{t,B_\rho}(\eta v^{p/2},\eta v^{p/2})\dt\nonumber\\
 &\quad\leq C(1+|p|)
 \left(d^{-\alpha}+\|b\|_\infty d^{-1}+\delta^{-1}\right)
 \int_J\int_{B_\rho}v^p\dx\dt.\label{eq:powerenergy}
\end{align}
The constant may depend on $p_*$ and is uniform as $p\to0$ from either side.
\end{proposition}
\begin{proof}
Test by $\eta^2v^{p-1}$. On $B_\rho\times B_\rho$, apply Lemma~\ref{lem:poweralgebra} and then \eqref{eq:cutoff}. For $x\in\supp\eta$ and $y\notin B_\rho$,
\[
 (u(x)-u(y))v(x)^{p-1}
 \leq v(x)^p+u_-(y)v(x)^{p-1}.
\]
By \eqref{eq:row}, the first term contributes at most $Cd^{-\alpha}\int_{B_\rho}v^p$. The second vanishes for $y\in B_4$ because $u\geq0$ there. For $y\notin B_4$, its contribution is bounded by
$\Theta(u_-;t,3,4)\int\eta^2v^{p-1}$. The choice of $h'$ in \eqref{eq:positive-shift} absorbs this term and the negative part of the source. For the drift, Lemma~\ref{lem:composition} gives
\begin{equation}\label{eq:powerdrift}
 \B_b(u,\eta^2v^{p-1})=-\frac1p\int v^p b\cdot\nabla(\eta^2)\dx.
\end{equation}
Its absolute value is at most $C|p|^{-1}\|b\|_\infty d^{-1}\int_{B_\rho}v^p$.

Write $Y(t)=\int\eta^2v^p$. Multiplication by $|p|$ gives
\[
 Y'(t)+c\E_{t,B_\rho}(\eta v^{p/2},\eta v^{p/2})
 \leq C(1+|p|)(d^{-\alpha}+\|b\|_\infty d^{-1})\int_{B_\rho}v^p
\]
when $p<0$. For $p>0$ the same inequality holds with $-Y'$ in place of $Y'$. Integrate forward for $p<0$, using a time cutoff that vanishes at the initial endpoint of $J$. For $p>0$, integrate backward from the terminal endpoint with the corresponding cutoff. In either case the endpoint term has the required sign, and the derivative of the cutoff contributes at most $C\delta^{-1}\int_J\int_{B_\rho}v^p$. Taking the supremum in time and bounding the integrated energy gives \eqref{eq:powerenergy}.

To justify the test, extend $r^{p-1}$ from $[\varepsilon,\infty)$ to a globally Lipschitz function and apply Lemma~\ref{lem:ACchain} to its primitive, which agrees with $r^p/p$ on this interval up to a constant. The factor $v^{p-1}\leq\varepsilon^{p-1}$ on the test support makes the term containing $h'\in L^1$ integrable. The constants in \eqref{eq:powerenergy} are independent of the regularization.
\end{proof}

Define, for $0\leq a\leq1$,
\begin{equation}\label{eq:momentfamilies}
 E_a=(-3-a/4,-1+a/4)\times B_{2+a/4},
 \qquad G_a=(-a/4,1)\times B_{1+a/4}.
\end{equation}
Thus $E_0=P_1$ and $G_0=F_1$. All constants below include the fixed volume normalizations for these sets. For negative powers on $G_a$ all estimates are first made up to a time $t<1$ and then extended by monotone convergence. The lower bound $v\geq\varepsilon$ controls these powers up to the open endpoint. The positive powers on $E_a$ only involve compact subintervals of $(-4,1)$.

\begin{lemma}[Moment estimates]\label{lem:moments}
Put $p_0=1/4$. For $0\leq a<c\leq1$ and $0<p\leq p_0/2$,
\begin{align}
 \|v\|_{L^{p_0}(E_a)}&\leq
 \left(\frac{C}{(c-a)^N}\right)^{1/p}\|v\|_{L^p(E_c)},\label{eq:posmom}\\
 \|v^{-1}\|_{L^{p_0}(G_a)}&\leq
 \left(\frac{C}{(c-a)^N}\right)^{1/p}\|v^{-1}\|_{L^p(G_c)}.\label{eq:negmom}
\end{align}
Moreover,
\begin{align}
 \|v\|_{L^1(E_0)}&\leq C\|v\|_{L^{p_0}(E_{1/2})},\label{eq:posupgrade}\\
 \|v^{-1}\|_{L^\infty(G_0)}&\leq C\|v^{-1}\|_{L^{p_0}(G_{1/2})}.\label{eq:neginfty}
\end{align}
\end{lemma}
\begin{proof}
Choose $p_*=(1+1/\kappa)/2<1$ in Lemma~\ref{lem:poweralgebra}. Combining \eqref{eq:powerenergy} with \eqref{eq:psob} gives the single-step bound
\begin{equation}\label{eq:moserstep}
 \|v\|_{L^{p\kappa}(E_a)}\leq
 \left(\frac{C(1+p)}{(c-a)^N}\right)^{1/p}\|v\|_{L^p(E_c)},
 \qquad 0<p\leq p_*.
\end{equation}
On $G_a\subset G_c$, taking the power $p=-\beta$ in \eqref{eq:powerenergy} gives the corresponding estimate for $v^{-1}$ with input exponent $\beta$ and output exponent $\beta\kappa$, for every $\beta>0$. The time gap in \eqref{eq:momentfamilies} is at the initial endpoint for $G_a\subset G_c$ and at the terminal endpoint for $E_a\subset E_c$.

For the inverse iteration use $\beta_j=\kappa^jp$ and gaps proportional to $(c-a)2^{-j-1}$. The logarithm of the product of constants is bounded by
\[
 \sum_{j=0}^\infty\frac{\log C+\log(1+\kappa^jp)+Nj\log2+N\log(1/(c-a))}{\kappa^jp}
 \leq\frac{C+N'\log(1/(c-a))}{p}
\]
for $p\leq p_0$. Letting the exponents tend to infinity bounds the $L^\infty$ norm of $v^{-1}$ on the smaller cylinder by its $L^p$ norm on the larger one, with the factor estimated above. This gives \eqref{eq:negmom} and \eqref{eq:neginfty}.

For \eqref{eq:posmom}, stop when the exponent first reaches or exceeds $p_0$ and use H\"older's inequality on the smaller cylinder. The finite product satisfies the same bound as above. For \eqref{eq:posupgrade}, start at $p_0$, iterate to $1/\kappa$, and reduce the last exponent to $1/\kappa$ by H\"older's inequality if necessary. One more application of \eqref{eq:moserstep} reaches $1$. All input exponents are at most $\max(p_0,1/\kappa)<p_*$, and the product of constants in this last iteration depends only on the fixed exponents and the structural data.
\end{proof}

\subsection{A weighted logarithmic inequality}

Choose a radial Lipschitz cutoff $\eta$ equal to one on $B_{5/2}$, zero outside $B_3$, and nonincreasing in the radius. Put $\theta=\eta^2$, $m_\theta=\int\theta$, and
\[
 D_\theta(w)=\frac12\iint_{B_3\times B_3}\min(\theta(x),\theta(y))|w(x)-w(y)|^2\nu_t(x,\dy)\dx,
 \qquad w_\theta=m_\theta^{-1}\int\theta w.
\]

Dyda and Kassmann \cite{DydaKassmann2013} use radial level sets to derive weighted Poincar\'e inequalities from unweighted estimates. Here the level sets of $\theta$ are balls on which \eqref{eq:lower} applies directly.

\begin{lemma}[Weighted Poincar\'e inequality]\label{lem:weightedpoincare}
For this cutoff and every $w\in H^s(B_3)$,
\begin{equation}\label{eq:weightedpoincare}
 \int\theta|w-w_\theta|^2\dx\leq C D_\theta(w).
\end{equation}
At scale $R$ the right side is $CR^\alpha D_\theta(w)$.
\end{lemma}
\begin{proof}
Use
\[
 \min(\theta(x),\theta(y))=\int_0^1\one_{\{\theta>q\}}(x)\one_{\{\theta>q\}}(y)\dd q.
\]
The superlevel sets are balls. Applying \eqref{eq:lower} on each such ball and integrating in $q$ gives
\[
 D_\theta(w)\geq\lambda\iint_{B_3\times B_3}
 \min(\theta(x),\theta(y))\frac{|w(x)-w(y)|^2}{|x-y|^{n+\alpha}}\dx\dy.
\]
Restrict $y$ to $B_{5/2}$ and $x$ to $B_3$. On this set the minimum is $\theta(x)$ and $|x-y|\leq6$. Jensen's inequality yields a lower bound $c\int\theta|w-w_{B_{5/2}}|^2$. The weighted mean minimizes the integral among constants, giving \eqref{eq:weightedpoincare}. Scaling gives the assertion on $B_{3R}$. In the application, $\log v\in H^s(B_3)$ for almost every time since $v\geq\varepsilon$ there.
\end{proof}

\begin{lemma}[Weighted logarithmic mean]\label{lem:logmean}
For $v$ in \eqref{eq:positive-shift}, let
\[
 W(t)=m_\theta^{-1}\int\theta(x)\log v(t,x)\dx.
\]
Then $W$ is locally absolutely continuous and
\begin{equation}\label{eq:logmean}
 W'(t)\geq cD_\theta(\log v)-C(1+\|b\|_\infty^2)
 \geq c'\int\theta|\log v-W(t)|^2\dx-C(1+\|b\|_\infty^2).
\end{equation}
\end{lemma}
\begin{proof}
For $a,b>0$ and $A,B\geq0$,
\begin{equation}\label{eq:logalgebra}
 (a-b)(A^2/a-B^2/b)
 \leq-\tfrac12\min(A,B)^2|\log(a/b)|^2+3(A-B)^2.
\end{equation}
By symmetry we may assume $A\geq B$. Write $d=A-B$ and $t=a/b$. The left-hand side of \eqref{eq:logalgebra} equals
\[
 -B^2(t+t^{-1}-2)+(2Bd+d^2)(1-t^{-1}).
\]
Write $Z=\sqrt t-1/\sqrt t$, so that $Z^2=t+t^{-1}-2\geq|\log t|^2$. For $t\leq1$ the second term is nonpositive. For $t\geq1$ use $1-t^{-1}\leq\min(Z,1)$ and $2BdZ\leq B^2Z^2/2+2d^2$. These bounds give \eqref{eq:logalgebra}.

Test the supersolution by $\eta^2/v$. Integrating \eqref{eq:logalgebra} over $B_4\times B_4$ bounds the interior form above by $-cD_\theta(\log v)+C$. The cross interaction is bounded above by
\[
 C+\Theta(u_-;t,3,4)\int\eta^2v^{-1}\dx.
\]
The shift $h'$ absorbs this last term and $f_-$. The transport contribution is
\[
 -\int\log v\,b\cdot\nabla\theta\dx
 =-2\int(\log v-W)\eta b\cdot\nabla\eta\dx.
\]
The equality uses $\int b\cdot\nabla\theta=0$. By \eqref{eq:weightedpoincare}, its absolute value is at most
\[
 C\|b\|_\infty D_\theta(\log v)^{1/2}
 \leq\tfrac c2D_\theta(\log v)+C\|b\|_\infty^2.
\]
Lemma~\ref{lem:ACchain} with a Lipschitz extension of $r\mapsto r^{-1}$ from $[\varepsilon,\infty)$ gives local absolute continuity of $W$ and identifies the time derivative as $m_\theta W'$ after the $h'$ term is included. Dividing by $m_\theta$ and applying \eqref{eq:weightedpoincare} gives \eqref{eq:logmean}.
\end{proof}

\begin{lemma}[One-sided logarithmic distribution estimates]\label{lem:logsets}
There is $a\in\R$ such that, for every $\ell>0$,
\begin{equation}\label{eq:logsets}
 |\{E_1:\log v>a+\ell\}|+|\{G_1:\log v<a-\ell\}|\leq C/\ell.
\end{equation}
\end{lemma}
\begin{proof}
Let $c_0=C(1+\|b\|_\infty^2)$ be the constant in \eqref{eq:logmean}, and put
\[
 z(t,x)=\log v(t,x)+c_0t,\qquad Z(t)=W(t)+c_0t.
\]
Then $Z'\geq c\int\theta|z-Z|^2\geq0$. Choose $\tau_*=-1/2$ and set $a=Z(\tau_*)$, using the continuous representative of $Z$.
For $t<\tau_*$, put $H(t)=a-Z(t)\geq0$. On the set $\{x\in B_{5/2}:z(t,x)>a+\ell\}$ one has $z-Z>\ell+H$. Thus
\[
 |\{x\in B_{5/2}:z(t,x)>a+\ell\}|
 \leq \frac{-H'(t)}{c(\ell+H(t))^2}.
\]
Since $-H'/(\ell+H)^2$ is the derivative of $(\ell+H)^{-1}$, integration over the past interval gives at most $1/(c\ell)$. On the future interval take $H=Z-a$. The set $\{x\in B_{5/2}:z(t,x)<a-\ell\}$ has measure at most $H'/(c(\ell+H)^2)$ for almost every time, which gives the same integral bound. The spatial sections of $E_1$ and $G_1$ lie in $B_{5/2}$, and their time intervals lie on opposite sides of $\tau_*$. To pass from $z$ to $\log v$, use $|c_0t|\leq4c_0$ on $\C_1$. For $\ell>8c_0$ apply the bounds at level $\ell/2$. For smaller $\ell$, the cylinder volumes give \eqref{eq:logsets} after increasing $C$.
\end{proof}

\subsection{Proof of weak Harnack}

\begin{proof}[Proof of Theorem~\ref{thm:main-wh}]
At unit scale, let $a_0$ be the level given by Lemma~\ref{lem:logsets}. Apply Lemma~\ref{lem:BG} to $e^{-a_0}v$ on $(E_r)$ and to $e^{a_0}v^{-1}$ on $(G_r)$. The moment hypotheses follow from \eqref{eq:posmom} and \eqref{eq:negmom}, respectively. The two level-set bounds in \eqref{eq:logsets} give the logarithmic hypotheses. Hence
\[
 \|v\|_{L^{p_0}(E_{1/2})}\leq Ce^{a_0},
 \qquad \|v^{-1}\|_{L^{p_0}(G_{1/2})}\leq Ce^{-a_0}.
\]
Equations~\eqref{eq:posupgrade} and \eqref{eq:neginfty} imply
\[
 \fint_{P_1}v\leq Ce^{a_0}\leq C\essinf_{F_1}v.
\]
Since $u\leq v$ in $\C_1$ and
$h(t)\leq\varepsilon+5\|f_-\|_\infty+T_1^-(u)$, letting $\varepsilon\downarrow0$ proves the unit-scale assertion. The transformation
\[
 \widetilde u(\tau,\xi)=u(t_0+R^\alpha\tau,x_0+R\xi),\qquad
 \widetilde b=R^{\alpha-1}b,\quad \widetilde f=R^\alpha f,
\]
\[
 \widetilde\nu_\tau(\xi,E)=R^\alpha\nu_{t_0+R^\alpha\tau}(x_0+R\xi,x_0+RE)
\]
preserves \eqref{eq:lower}--\eqref{eq:row}, with the coefficients on the right evaluated at the transformed arguments. Since $\int\widetilde\Theta_-\dd\tau=T_R^-(u)$ and $\|\widetilde b\|_{L^\infty(\C_1)}=M_R$, the unit-scale estimate gives \eqref{eq:wh}.
\end{proof}

\begin{corollary}[Growth from a positive-measure set]\label{cor:growth}
In the setting of Theorem~\ref{thm:main-wh}, if
\[
 |\{u\geq k\}\cap P_R|\geq\nu|P_R|,
 \qquad k>0,\quad0<\nu\leq1,
\]
then
\begin{equation}\label{eq:growth}
 \essinf_{F_R}u\geq c\nu k-C\left(R^\alpha\|f_-\|_\infty+T_R^-(u)\right).
\end{equation}
\end{corollary}
\begin{proof}
The average on the left of \eqref{eq:wh} is at least $\nu k$.
\end{proof}

\section{Continuity and the dimension threshold}\label{sec:holder}

\subsection{Oscillation with a time-integrable tail}

Normalize to $Q_1=(-1,0)\times B_1$. Write $F=\|f\|_\infty$ and, for Theorem~\ref{thm:main-holder}, set
\[
 \mu(\delta)=\sup_{\substack{J\subset(-1,0)\text{ interval}\\ |J|\leq\delta}}
 \int_J\Theta(t)\dt .
\]
Fix any $z=(t_z,x_z)\in Q_{1/4}$, put $r_0=1/16$, and write $r_j=r_0\rho^j$, $a=\rho^\alpha$ for a small structural $\rho<1/8$. Use the actual extrema
\[
 m_j=\essinf_{Q_{r_j}(z)}u,\qquad M_j=\esssup_{Q_{r_j}(z)}u,\qquad d_j=M_j-m_j.
\]
In this subsection $U$ bounds $|u|$ in $Q_1$. We claim
\begin{equation}\label{eq:oscinduction}
 d_{j+1}\leq \theta_0 d_j+C\sum_{i<j}a^{j-i}d_i+C h_j,\qquad
 h_j=(U+F)a^{j+1}+\mu(5r_{j+1}^\alpha),
\end{equation}
where $0<\theta_0<1$ and $C$ are independent of $\rho$.

Indeed, take $r=r_{j+1}$ and use the cylinder $\C_r$ with center $(t_z-r^\alpha,x_z)$. Its outer cylinder is $(t_z-5r^\alpha,t_z)\times B_{4r}(x_z)\subset Q_{r_j}(z)$, and its future cylinder is $Q_r(z)$. Unless $d_j=0$, one of $l=u-m_j$ and $l=M_j-u$ is at least $d_j/2$ on at least half of $P_r$. Apply Corollary~\ref{cor:growth} to that function. The negative part vanishes up to radius $r_j$. On $B_{r_i}(x_z)\setminus B_{r_{i+1}}(x_z)$ for $i<j$, it is at most $d_i$ throughout the relevant times. The distance to $B_{3r}(x_z)$ is at least $r_{i+1}/2$. By \eqref{eq:row}, the integrated contribution is at most $C(r/r_{i+1})^\alpha d_i$. Beyond $B_{r_0}(x_z)$ the contribution from the level and from values inside $B_1$ is at most $CUr^\alpha$ by the fixed separation. Since $B_{3r}(x_z)\subset B_{1/2}$, the remaining part is bounded by $\mu(5r^\alpha)$. The gain $cd_j/4$ in \eqref{eq:growth} now gives \eqref{eq:oscinduction}.

Choose $\theta_0<\theta<1$, then decrease $\rho$ so that $a<\theta$ and $Ca/(\theta-a)\leq\theta-\theta_0$. Define $e_0=2U$ and $e_{j+1}=\theta e_j+Ch_j$. Since $e_i\leq\theta^{i-j}e_j$ for $i<j$, induction in \eqref{eq:oscinduction} gives
\begin{equation}\label{eq:envelope}
 \osc_{Q_{r_j}(z)}u\leq e_j
 =2U\theta^j+C\sum_{i=0}^{j-1}\theta^{j-1-i}h_i .
\end{equation}
Absolute continuity of the integral gives $h_j\to0$. Splitting the sum at any fixed index and then sending that index to infinity shows $e_j\to0$, without a summability condition on $\mu(5r_j^\alpha)$.

The nested closed intervals $[m_j,M_j]$ shrink to a point. The common value defines a representative. Indeed, $Q_r(z)$ lies in the $d_\alpha$-ball of radius $2r$ centered at $z$, with comparable volume. Differentiation for the doubling family of metric balls therefore implies differentiation along the backward cylinders, whose averages lie in the corresponding intervals. For two points at distance $d$ with $2d\leq r_0$, choose $j$ with $r_{j+1}<2d\leq r_j$. Sufficiently small backward cylinders at both points lie in $Q_{r_j}$ at the later point. Thus their values differ by at most $e_j$. To obtain a continuous nondecreasing modulus, put
\[
 E_j=\sup_{k\geq j}\min\{2U,e_k\},\qquad
 \omega(0)=0,\qquad \omega(r_j/2)=E_{\max\{j-1,0\}} .
\]
Interpolate linearly between consecutive nodes and set $\omega(d)=2U$ for $d\geq r_0/2$. Both endpoint values on $[r_{j+1}/2,r_j/2]$ dominate $\min\{2U,e_j\}$. Since $E_0=2U$ and $E_j\to0$, this gives the asserted modulus.

If $q>1$, then $\mu(\delta)\leq A_q\delta^{1-1/q}$ at unit scale. Choose $\rho$ smaller if necessary so that $a^{1-1/q}<\theta$ and $\rho<\theta$. The sum in \eqref{eq:envelope} is bounded by $C(U+F+A_q)\theta^j$. Taking $\gamma=\log\theta/\log\rho$ and using the trivial bound $2U$ for larger distances proves \eqref{eq:holder} after rescaling. On the original cylinder the modulus uses the same formula with $r_j$ in units of $R$, $F$ replaced by $R^\alpha F$, and $\mu(\delta)$ computed on subintervals of $I_R$ of length at most $R^\alpha\delta$. This proves Theorem~\ref{thm:main-holder}.

\subsection{Removing the tail assumption below the threshold}

\begin{proof}[Proof of Theorem~\ref{thm:threshold}, part (1)]
Apply Proposition~\ref{prop:lowbound} to both signs at unit scale. We can now take $U=C(U_2+F)$ as a bound in $Q_{1/2}$. Use the same centers and radii as above, so $Q_{r_0}(z)\subset Q_{1/2}$. In the growth step write $l=\sigma u+c_j$, where $\sigma=\pm1$ and $|c_j|\leq U$. Let $0\leq\psi\leq1$ be smooth, equal to one on $B_{r_0}(x_z)$ and supported in $B_{2r_0}(x_z)$. On $I=(t_z-5r^\alpha,t_z)$ put
\[
 g=(1-\psi)(\sigma u)_-,\qquad
 S(t,x)=\one_{B_{4r}(x_z)}(x)\int g(t,y)\nu_t(x,\dy).
\]
By \eqref{eq:schur}, $\|S\|_{L^\infty(I;L^2)}\leq CU_2$. Let $w$ be the whole-space energy solution with source $S$ and zero initial value at $\inf I$. Then $w\geq0$ and
\begin{equation}\label{eq:compensation}
 \|w\|_{L^\infty(I\times\R^n)}\leq CU_2\int_0^{5r^\alpha}\tau^{-n/(2\alpha)}\dd\tau
 \leq CU_2r^{\alpha-n/2}.
\end{equation}
Indeed, pairing with a backward homogeneous solution with terminal datum $\phi\in L^1\cap L^2$ gives
$(w(t),\phi)=\int_{\inf I}^t(S(\tau),U(t,\tau)^*\phi)\dd\tau$, where $U(t,\tau)$ denotes the evolution of Section~\ref{sec:global}. Apply the adjoint $L^1$ to $L^2$ estimate there and use duality. This is where the strict dimension inequality enters the oscillation argument.

The function $l+g+w$ has the same source $\sigma f$ as $l$ in $\C_r$. Indeed $g\in\X(I)$, it vanishes near the testing region, and its form contribution there is $-S$. It needs no time derivative outside the cylinder. This corrected function dominates $l$ and retains its positive-measure set. Its negative tail on the earlier annuli is bounded as before. Beyond $B_{r_0}(x_z)$ the negative part is at most $2U$, because $\sigma u+g=(\sigma u)_+-\psi(\sigma u)_-$ and the support of $\psi$ stays inside the region of boundedness. Apply \eqref{eq:growth}, then subtract the bound \eqref{eq:compensation} on $Q_r(z)$, where $g=0$. This proves \eqref{eq:oscinduction} with
\[
 h_j=(U+F)a^{j+1}+U_2 r_{j+1}^{\alpha-n/2}.
\]
Choose $\rho$ so that also $\rho^{\alpha-n/2}<\theta$. Equation~\eqref{eq:envelope} and the preceding representative argument give \eqref{eq:lowholder}.
\end{proof}

\begin{corollary}[Globally bounded solutions and positive times]\label{cor:holder-global}
If $u$ is bounded on the full spatial slab underlying $Q_R$, the tail term in \eqref{eq:holder} is bounded by $C\|u\|_{L^\infty(I_R\times\R^n)}$. For the homogeneous Cauchy problem with $u_0\in L^2$, the solution is locally H\"older continuous in $(0,T)\times\R^n$.
\end{corollary}
\begin{proof}
The first assertion follows from \eqref{eq:boundedtail}. For every $\tau>0$, Proposition~\ref{prop:smoothing} bounds the solution on $[\tau,T]\times\R^n$. Apply Theorem~\ref{thm:main-holder} to cylinders starting after $\tau$.
\end{proof}

\subsection{Accumulation at and above the critical dimension}

\begin{proof}[Proof of Theorem~\ref{thm:threshold}, part (2)]
Write $\Omega=B_1$, $e=e_1$, $\varepsilon_j=\varepsilon_0\, 16^{-j}$ and $\delta_j=\varepsilon_j^\alpha$, $j\geq1$. Use three sets at each scale,
\[
 A_j=B_{\varepsilon_j}((1-4\varepsilon_j)e),\qquad
 E_j=B_{\varepsilon_j}((1+4\varepsilon_j)e),\qquad
 D_j=\{x:\varepsilon_j<|x|<2\varepsilon_j\}.
\]
Take $\varepsilon_0$ sufficiently small. The $A_j$ approach the boundary from inside, the $E_j$ approach from outside, and the $D_j$ surround the origin. All these sets are pairwise disjoint. With $m_j=\max(|A_j|,|D_j|)$ put
\begin{equation}\label{eq:twokernel}
 \begin{aligned}
 K(x,y)&=|x-y|^{-n-\alpha}+J(x,y),\\
 J(x,y)&=\sum_{j\geq1}m_j^{-1}
 \big(\one_{A_j}(x)\one_{D_j}(y)+\one_{D_j}(x)\one_{A_j}(y)\big).
 \end{aligned}
\end{equation}
The added jumps have lengths between $1/2$ and $2$ and row mass $q(x)\leq1$. Hence \eqref{eq:row} holds, and the stable part gives \eqref{eq:lower}. By Lemma~\ref{lem:upper} the upper form bound follows as well. We have $J(x,y)=0$ whenever $x\notin\Omega$ or $y\notin\Omega$.

Fix $t_*\in(-(1/4)^\alpha,0)$ and set
\[
 s_j=t_*-6\sum_{k\geq j}\delta_k,\qquad t_j=s_j+6\delta_j=s_{j+1}.
\]
Decrease $\varepsilon_0$ so that $s_1>-(1/4)^\alpha$. Take $\psi\in C_c^\infty(B_1)$ nonnegative with positive integral. Put $a_j=1/j$, $G_j=a_j\varepsilon_j^{-\alpha}$ and
\[
 g_j(t,y)=G_j\one_{(s_j,s_j+4\delta_j)}(t)
 \psi\left(\frac{y-(1+4\varepsilon_j)e}{\varepsilon_j}\right),
 \qquad g=\sum_{j\geq1}g_j.
\]
The spatial supports lie in $E_j$. The disjoint time intervals and fractional scaling yield
\begin{equation}\label{eq:criticalcost}
 \|g\|_{L^\infty_tL^2_x}^2\leq C\sup_j a_j^2\varepsilon_j^{n-2\alpha},\qquad
 \int_{-1}^0\|g(t)\|_{H^s}^2\dt\leq C\sum_j a_j^2\varepsilon_j^{n-2\alpha}.
\end{equation}
Both are finite even at $n=2\alpha$.

Let $w$ solve \eqref{eq:killed} on $(-1,0)\times\Omega$ with
$\ip{G(t)}{\phi}=-\E_t(g(t),\phi)$, $\phi\in V_\Omega$. By \eqref{eq:upper}, $G\in L^2_tV_\Omega'$. For nonnegative $\phi$ the functional is nonnegative by disjointness of supports and symmetry. Thus $w\geq0$ and $u=w+g\in\X((-1,0))$ solves the homogeneous equation in $Q_1$. In particular the construction requires only a dual-space bound for the combined forcing. Since the extra jumps stay inside $\Omega$,
\[
 \Theta(u;t,1/2,1)\leq C\|g(t)\|_1\leq C\sup_j a_j\varepsilon_j^{n-\alpha}.
\]

Let $w_j$ be the interior solution for $g_j$ alone. By positivity and linearity $w\geq\sum_{j=1}^Nw_j$ for each $N$. Write $L_0$ for the stable operator with kernel $|x-y|^{-n-\alpha}$ and $Tw(x)=\int_\Omega J(x,y)w(y)\dy$. For each single pulse we have in $\Omega$
\begin{equation}\label{eq:twosources}
 (\partial_t+L_0+1)w_j
 =(1-q)w_j+Tw_j+F_j,\qquad
 F_j(t,x)=\int_{\Omega^c}g_j(t,y)|x-y|^{-n-\alpha}\dy .
\end{equation}
All terms on the right are nonnegative. During the pulse $F_j\geq cG_j\delta_j^{-1}$ on $A_j$ since $|x-y|\leq10\varepsilon_j$ for $x\in A_j$, $y\in E_j$.

Here is the comparison at the two successive locations. A nonnegative smooth bump $\phi_j$ obtained from a fixed compactly supported bump by translation and dilation by $\varepsilon_j$ satisfies $L_0\phi_j\leq C\delta_j^{-1}$ everywhere and $L_0\phi_j\leq0$ off its support. This follows from scaling and the symmetric second difference formula, using $\alpha<2$. Let $p(\tau)=\min(1,\max(0,\tau))$. Use a bump supported in $A_j$, equal to one on its concentric half-ball. Then
\[
 c_1G_j p((t-s_j)/\delta_j)\phi_j(x)
\]
is a subsolution of \eqref{eq:twosources} up to $s_j+4\delta_j$ for sufficiently small $c_1>0$. Indeed its left side is at most $Cc_1G_j/\delta_j$ on the support and is nonpositive elsewhere. Comparison by the positive part gives $w_j\geq c_1G_j$ on the half-ball from $s_j+\delta_j$ to $s_j+4\delta_j$. Thus $Tw_j\geq cG_j$ on $D_j$ in this interval. Start the ramp there at $s_j+\delta_j$, with amplitude $c_2G_j\delta_j$ and a fixed rescaled bump supported in $D_j$ that equals one on a subannulus $D_j'$ of comparable volume. The same test gives
\[
 w_j\geq c_2 a_j\quad\text{on }
 (s_j+2\delta_j,s_j+4\delta_j)\times D_j'.
\]

All terms on the right of \eqref{eq:twosources} are nonnegative, so $(\partial_t+L_0)(e^tw_j)\geq0$ in $\Omega$. We may thus use $e^tw_j$ as a nonnegative supersolution for the stable operator with zero source. Apply Corollary~\ref{cor:growth} at radius $\varepsilon_j$ with center $(s_j+5\delta_j,0)$. The past interval is exactly the one just used, and $|D_j'|/|B_{2\varepsilon_j}|$ is bounded below. Consequently $w_j\geq c a_j$ on $(s_j+5\delta_j,t_j)\times B_{\varepsilon_j}$. The bound persists at $t_j$ because the trace is continuous in $L^2(\Omega)$ and the cone of nonnegative functions is closed in $L^2(B_{\varepsilon_j})$.

To retain these contributions choose a smooth bump $0\leq\phi\leq1$, supported in $\overline B_1$, positive on $B_1$ and flat at the boundary. Then $L_0\phi\leq C\phi$ everywhere. Indeed $L_0\phi$ is continuous and strictly negative on $\partial B_1$ and nonpositive outside the ball. Its positive part is thus supported where $\phi$ has a positive minimum. Compare $w_j$ after $t_j$ with
\[
 c a_j\exp\big(-(1+C/\delta_j)(t-t_j)\big)\phi(x/\varepsilon_j).
\]
This is a subsolution for $\partial_t+L_0+1$ with ordered initial and exterior values. For $j\leq N$, $t_N<t<t_*$ and $|x|<\varepsilon_N/2$ we have
\[
 0<t-t_j\leq t_*-t_j=\frac{6\delta_j}{16^\alpha-1},
 \qquad
 \phi(x/\varepsilon_j)\geq\min_{\overline B_{1/2}}\phi>0 .
\]
Hence the lower bound from each comparison is a fixed multiple of $a_j$, uniformly in $j$ and $N$. Summing gives
\[
 u(t,x)\geq c\sum_{j=1}^N j^{-1}
 \quad\text{for a.e. }(t,x)\in(t_N,t_*)\times B_{\varepsilon_N/2}.
\]
Each set has positive measure. This proves \eqref{eq:counter}, including the critical case where \eqref{eq:criticalcost} sums the squared amplitudes.
\end{proof}

\section{Positive tails and the parabolic Harnack inequality}\label{sec:full}

\subsection{Incoming mass and the backward equation}

First we prove an estimate which is independent of jump smoothness.

\begin{lemma}[Interior lower bound for the adjoint]\label{lem:torsion}
Let $D$ be a ball, $J$ a bounded interval, and let $z$ be the solution with zero exterior values of
\[
 -z'+A_D(t)^*z=1\quad\text{in }J\times D,\qquad z(\sup J)=0.
\]
If $J'\Subset J$, $A\subset D$, $0<r\leq1$, $\dist(A,D^c)>5r$ and $\dist(J',\partial J)>6r^\alpha$, then
\[
 z\geq c r^\alpha\qquad\text{a.e. on }J'\times A.
\]
The constant depends only on $n,s,\lambda,\Lambda$ and an upper bound for $r^{\alpha-1}\|b\|_{L^\infty(J\times D)}$.
\end{lemma}
\begin{proof}
Reverse time, so that the drift changes sign and the solution is nonnegative. At any target point place a cylinder of radius $r$ with that point at the center of its future window. The larger spatial ball of radius $5r$ and the whole time interval of the cylinder remain in the equation domain. Rescale to $\C_1$ and divide the solution by $r^\alpha$ to keep the source equal to one. In $(-4,1)\times B_5$ solve the zero-initial, zero-exterior problem for the rescaled operator with right side $\one_{P_1}$. Denote this auxiliary solution by $y$. By comparison it lies below the rescaled solution.

Set $m=\int_{P_1}y$. The energy identity gives
\[
 \esssup_{-4<t<1}\|y(t)\|_2^2+\int_{-4}^1\|y(t)\|_{H^s}^2\dt\leq C m .
\]
Fix a nonzero nonnegative $\varphi\in C_c^\infty(P_1)$. In the rescaled equation,
\[
 0<\int_{P_1}\varphi
 =-\int_{P_1} y\,\partial_t\varphi+\int_{-4}^1 a_t(y,\varphi)\dt
 \leq C_\varphi m^{1/2}.
\]
Here the drift is bounded on $B_5$. Its pairing can be estimated directly by $\int |y||b||\nabla\varphi|$. Thus $m\geq c>0$. Theorem~\ref{thm:main-wh} applied to $y$ in $\C_1$ gives $\essinf_{F_1}y\geq c$. Scaling back and taking a countable subcover of the future windows prove the assertion.
\end{proof}

Work now in $\C_1$ with $u$ as in Theorem~\ref{thm:main-h}. For the moment use only the structural assumptions. Set $F=\|f\|_{L^\infty(\C_1)}$ and
\[
 v=u+F(t+4),\qquad H=\essinf_{F_1}u+5F .
\]
Since $v$ is a nonnegative supersolution with nonnegative source and zero negative tail, Theorem~\ref{thm:main-wh} gives
\begin{equation}\label{eq:pastmoment}
 \int_{P_1}v\leq CH .
\end{equation}
For $0\leq a\leq1$ let
\[
 U_a=J_a\times B_{R_a},\qquad
 J_a=(-5/2-a/2,-2+a/2),\qquad R_a=1+a/2 .
\]
We have $U_0=H_1$ and $U_1\subset P_1$. For $0\leq a<\xi\leq1$ put
\[
 R_m=(R_a+R_\xi)/2,\quad d=(R_\xi-R_m)/4,\quad
 A=B_{R_m+d},\quad D=B_{R_\xi}.
\]

\begin{proposition}[Integrated incoming mass]\label{prop:mass}
For $\xi<c\leq1$ and $r=\frac1{16}\min\{d,(c-\xi)^{1/\alpha}\}$ one has
\begin{equation}\label{eq:mass}
 \int_{J_\xi}\int_A\int_{D^c}u(t,y)\nu_t(x,\dy)\dx\dt
 \leq C r^{-\alpha}\int_{U_c}v .
\end{equation}
No density is required.
\end{proposition}
\begin{proof}
Let $G(t,x)=\one_{J_\xi}(t)\one_A(x)\int_{D^c}u(t,y)\nu_t(x,\dy)$, which lies in $L^2(J_c\times D)$ by \eqref{eq:schur}. Solve \eqref{eq:killed} on $J_c\times D$ with this source. Equation~\eqref{eq:boundarycredit} gives $0\leq w\leq v$. Let $z$ solve the backward problem of Lemma~\ref{lem:torsion} on the same cylinder. Its lower bound applies on $J_\xi\times A$ since the spatial margin is $3d$ and the time margin is $(c-\xi)/2$. The product rule for $w,z$ gives
\[
 c_0 r^\alpha\int_{J_c}\!\int_D G
 \leq\int_{J_c}\!\int_D Gz
 =\int_{J_c}\!\int_D w
 \leq\int_{U_c}v .
\]
The initial and terminal terms vanish at opposite ends. This proves \eqref{eq:mass}.
\end{proof}

\subsection{Spatial averaging of the incoming mass}

Suppose now that \eqref{eq:ujs} holds up to radius one. We first record a qualitative consequence.

\begin{lemma}\label{lem:ujsupper}
Under symmetry and \eqref{eq:row}, upper jumping smoothness up to one implies \eqref{eq:pointwise} with $C_*=C(n,\alpha)\Lambda C_J$.
\end{lemma}
\begin{proof}
If $|x-y|\geq h$ and $0<h\leq1$, take the average in \eqref{eq:ujs} at radius $h/4$. Then
\[
 K(t;x,y)\leq\frac{C_J}{|B_{h/4}|}\int_{|y-z|\geq3h/4}K(t;y,z)\dd z
 \leq C\Lambda C_J h^{-n-\alpha}.
\]
\end{proof}

It follows from Lemma~\ref{lem:initialbound} that $M(a)=\esssup_{U_a}v$ is bounded on $[0,1]$. No numerical bound for $M(1)$ will enter the conclusion. Define
\[
 S_{a,\xi}=\int_{J_\xi}\Theta(u;t,R_m,R_\xi)\dt .
\]

\begin{lemma}[Earlier positive tail]\label{lem:earliertail}
For $0\leq a<\xi<c\leq1$,
\begin{equation}\label{eq:earliertail}
 S_{a,\xi}\leq C C_J d^{-n} r^{-\alpha} H
\end{equation}
with $r$ as in Proposition~\ref{prop:mass}.
\end{lemma}
\begin{proof}
For almost every $z\in B_{R_m}$ and $y\in D^c$, the ball $B_d(z)$ lies in $A$ and $4d\leq|z-y|$. Hence for almost every $t$,
\[
 \int_{D^c}u(t,y)K(t;z,y)\dy
 \leq \frac{C_J}{|B_d|}\int_A\!\int_{D^c}u(t,y)K(t;x,y)\dy\dx .
\]
Take the essential supremum in $z$, then integrate and use \eqref{eq:mass} and~\eqref{eq:pastmoment}.
\end{proof}

\subsection{Interpolation for the local supremum}

\begin{lemma}[Local interpolation with an integrated tail]\label{lem:localinterpolation}
For $0\leq a<\xi\leq1$ and every $\delta\in(0,1)$,
\begin{equation}\label{eq:localinterpolation}
 \esssup_{U_a}u\leq\delta M(\xi)+C_\delta(\xi-a)^{-N_\delta}
 \|u\|_{L^2(U_\xi)}+C S_{a,\xi}+CF.
\end{equation}
\end{lemma}
\begin{proof}
On $J_\xi$, put
\[
 \ell(t)=\int_{\inf J_\xi}^t\left(F+\Theta(u;\tau,R_m,R_\xi)\right)\dd\tau,
 \qquad z=u-\ell(t).
\]
By Lemma~\ref{lem:ACchain}, we may test $u$ at the moving levels $\ell(t)+k_j$ to estimate the positive truncations of $z$. The derivative $\ell'$ absorbs the source term and the tail from $B_{R_\xi}^c$ in \eqref{eq:trunc}. For clarity, use the levels of Proposition~\ref{prop:localbound} with
\[
 D_j=B_{R_a+2^{-j}(R_m-R_a)},\qquad
 I_j=J_{a+2^{-j}(\xi-a)},\qquad
 A_j=\int_{I_j\times D_j}(z-k_j)_+^2 .
\]
Use $A_{-1}=\int_{U_\xi}u^2$. Spatial and time cutoffs for step $j$ have first derivatives bounded by \mbox{$C2^j/(\xi-a)$} and equal one on the next cylinder. Only the gap at the initial time is needed. Split the form at each outer radius and keep the cutoff support a fixed fraction of the radial gap inside it. On the remaining annulus inside $B_{R_\xi}$, we have $u\leq M(\xi)$, so \eqref{eq:row} bounds its contribution by $C2^{\alpha j}(\xi-a)^{-\alpha}M(\xi)$. Since $z_+\leq u$, the integrals $A_j$ satisfy
\[
 A_{j+1}\leq C(\xi-a)^{-N}2^{Nj}k^{-2(\kappa-1)}
 (1+M(\xi)/k)^\kappa A_{j-1}^\kappa.
\]
The constants in this recurrence are independent of $C_J$. Choose
\[
 k=\delta M(\xi)+C_\delta(\xi-a)^{-N_\delta}\|u\|_{L^2(U_\xi)}.
\]
If $M(\xi)=0$ the result is immediate. Otherwise $M(\xi)/k\leq\delta^{-1}$. Increasing $C_\delta$ and $N_\delta$ makes $A_{-1}/k^2$ small enough for Lemma~\ref{lem:iteration}, and hence $z\leq k$ on $U_a$. Since $0\leq\ell(t)\leq S_{a,\xi}+C F$ on $J_a$, adding $\ell$ gives \eqref{eq:localinterpolation} with a tail coefficient independent of $k$.
\end{proof}

\subsection{Absorption on nested cylinders}

\begin{proof}[Proof of Theorem~\ref{thm:main-h}]
At unit scale fix $0\leq a<c\leq1$ and set $\xi=(a+c)/2$. Because $u\leq v\leq M(c)$ on $U_\xi$, equation \eqref{eq:pastmoment} gives
\[
 \|u\|_{L^2(U_\xi)}\leq\left(M(c)\int_{U_\xi}u\right)^{1/2}
 \leq C M(c)^{1/2}H^{1/2}.
\]
Take $\delta=1/4$ in Lemma~\ref{lem:localinterpolation}. Young's inequality bounds its $L^2$ term by $M(c)/4+C(c-a)^{-N}H$. Since $\xi=(a+c)/2$ and $\alpha\geq1$, both $d$ and $r$ in Lemma~\ref{lem:earliertail} are bounded below by a fixed multiple of $c-a$. Thus the tail term is at most $C C_J(c-a)^{-n-\alpha}H$. Using $v-u\leq5F\leq H$ and $C_J\geq1$, we get
\begin{equation}\label{eq:supabsorb}
 M(a)\leq\tfrac12 M(c)+C C_J(c-a)^{-N}H .
\end{equation}
Apply Lemma~\ref{lem:absorption} on $[0,1]$ to obtain $M(0)\leq C C_J H$. Rescaling as in Theorem~\ref{thm:main-wh} gives \eqref{eq:fullh}, since only averaging radii at most one were used in the normalized cylinder.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:criterion}]
Apply Theorem~\ref{thm:main-h} with $f=0$ for each $R\leq L$. We have $M_R\leq L^{\alpha-1}\|b\|_\infty$, so the same $C$ works throughout this range. The lower estimates proved in Section~\ref{sec:pulses} and monotonicity of $\mathsf J$ give the equivalence. For $\alpha=1$ take the supremum over finite $L$.
\end{proof}

\section{Examples and the dependence on scale}\label{sec:examples}

\subsection{The order of the jump constant}

\begin{example}\label{ex:concentrated}
There are time-independent jump densities with fixed structural bounds for which $\mathsf J(1)$, $\mathsf P(1)$ and $\mathsf H(1)$ are all comparable to $\varepsilon^{-n}$ as $\varepsilon\downarrow0$. The comparison holds for every fixed bounded incompressible drift.
\end{example}
\begin{proof}
Take $A=B_\varepsilon(0)$, $D=B_\varepsilon(e_1)$, $0<\varepsilon<1/32$, $m=|A|$ and
\begin{equation}\label{eq:spikekernel}
 K_\varepsilon(x,y)=|x-y|^{-n-\alpha}
 +m^{-1}\big(\one_A(x)\one_D(y)+\one_D(x)\one_A(y)\big).
\end{equation}
The added row mass is at most one and its jump lengths lie in $[15/16,17/16]$. Thus \eqref{eq:lower} and \eqref{eq:row} hold uniformly. For $x\in A$, $y\in D$, the average over $B_{1/8}(x)$ is at most $C+|B_{1/8}|^{-1}$, whereas $K_\varepsilon(x,y)\geq m^{-1}$. Conversely, $K_\varepsilon\leq C m^{-1}|x-y|^{-n-\alpha}$ and every admissible average of the stable part is at least $(5/4)^{-n-\alpha}|x-y|^{-n-\alpha}$. Thus $\mathsf J(1)$ is comparable to $m^{-1}$ and \eqref{eq:criterion} gives the other two comparisons.
\end{proof}

The single kernel in \eqref{eq:twokernel} has $\mathsf J(L)=\infty$ for every $L>0$. Indeed, at any fixed radius smaller than $\min(L,1/8)$, the row bound and symmetry bound the averages on $A_j\times D_j$ uniformly in $j$, while $m_j^{-1}\to\infty$. An example without a density is
\[
 \nu_t(x,\dy)=|x-y|^{-n-\alpha}\dy
 +a(t)\big(\delta_{x+e_1}+\delta_{x-e_1}\big)(\dy),
\]
where $a$ is bounded, nonnegative and positive on a set of times of positive measure. The drift cannot restore \eqref{eq:homH} uniformly on any range $0<R\leq L$ in either example. In the second case this follows already from \eqref{eq:measuredomination}.

\subsection{Large scales and translation by the drift}

\begin{example}\label{ex:drift}
If $\alpha>1$, the stable kernel with nonzero constant drift $b$ satisfies \mbox{$\sup_L\mathsf H(L)=\infty$}.
\end{example}
\begin{proof}
In rescaled coordinates let $V(\tau,\xi)$ solve the stable heat equation without drift from nonzero nonnegative $C_c^\infty$ data at $\tau=-4$. Take $\tau_0=-9/4$ and
\[
 v_R(\tau,\xi)=V(\tau,\xi-R^{\alpha-1}b(\tau-\tau_0)).
\]
This solves the rescaled equation on $\C_1$ for physical radius $R$ and belongs to the slab energy class. Choose the data so that $V(\tau_0,0)>0$. For instance take the convolution of a nonzero nonnegative smooth bump with its reflection. Fourier transformation gives a positive integral at the origin since the heat multiplier is $\exp(-c(\tau_0+4)|\xi|^\alpha)$ and the transformed datum is a squared modulus. The same formula gives continuity at positive elapsed times and decay at spatial infinity by the Riemann--Lebesgue lemma. Hence the past supremum is bounded below by $V(\tau_0,0)$, while the future infimum is at most $v_R(1/2,0)\to0$. Scaling back proves the claim.
\end{proof}

\subsection{A kernel supported on alternating annuli}

\begin{example}\label{ex:annular}
Let
\[
 \mathcal A=\bigcup_{j\in\mathbb Z}[2^j,\tfrac32\,2^j],\qquad
 K_{\mathcal A}(x,y)=\one_{\mathcal A}(|x-y|)|x-y|^{-n-\alpha}.
\]
This kernel satisfies \eqref{eq:lower}--\eqref{eq:row} and \eqref{eq:ujs}. For every $j\in\mathbb Z$ it vanishes on the annulus $\tfrac32\,2^j<|x-y|<2^{j+1}$.
\end{example}
\begin{proof}
Symmetry, the upper form bound, and the row bound follow from
$0\leq K_{\mathcal A}(x,y)\leq|x-y|^{-n-\alpha}$ and
\[
 \int_{|z|\geq r}|z|^{-n-\alpha}\dd z
 =\frac{|\mathbb S^{n-1}|}{\alpha}r^{-\alpha}.
\]
For the lower form bound on a ball $D$, write
\[
 Q_{\mathcal A}(v;D)=\iint_{D\times D}
 \one_{\mathcal A}(|x-y|)\frac{|v(x)-v(y)|^2}{|x-y|^{n+\alpha}}\dx\dy.
\]
Suppose $x,y\in D$ and $r=|y-x|\in(3a/2,2a)$, with $a=2^j$. Set $z=y-x$ and $w=x+2z/3$. The ball $D$ is convex, so $w\in D$. The two segments have lengths
\[
 |w-x|=2r/3\in(a,4a/3)\subset\mathcal A,\qquad
 |y-w|=r/3\in(a/2,2a/3)\subset\mathcal A.
\]
By $|v(x)-v(y)|^2\leq2|v(x)-v(w)|^2+2|v(w)-v(y)|^2$, the missing pairs contribute at most the sum of two integrals. In the first, change $(x,z)$ to $(x,z_1)$ with $z_1=2z/3$. In the second, use $(w,z_2)$ with $z_2=z/3$. The Jacobian and the kernel weight give the factors $(2/3)^\alpha$ and $(1/3)^\alpha$, respectively. Each map is injective on the union of the missing annuli, and its image consists of pairs in $D\times D$ with separation in $\mathcal A$. Enlarging the two integration domains to all such pairs gives
\begin{equation}\label{eq:annularcoercivity}
 [v]_{s,D}^2\leq
 \left(1+2(2/3)^\alpha+2(1/3)^\alpha\right)Q_{\mathcal A}(v;D).
\end{equation}
Since $\E_{K_{\mathcal A},D}(v,v)=Q_{\mathcal A}(v;D)/2$, \eqref{eq:lower} holds with
\[
 \lambda=\left[2\left(1+2(2/3)^\alpha+2(1/3)^\alpha\right)\right]^{-1}.
\]

To verify \eqref{eq:ujs}, fix $h$ with $d=|h|\in[a,3a/2]$ and let $0<r\leq d/4$. Write $e=h/d$. Take $h_*=h+(r/4)e$ if $d\leq5a/4$, and $h_*=h-(r/4)e$ otherwise. In either case
\begin{equation}\label{eq:annularball}
 B_{r/8}(h_*)\subset B_r(h)\cap\{z:a<|z|<3a/2\}.
\end{equation}
The shift moves $h$ away from the nearer of the two annular boundaries by $r/4$. The distance from $h_*$ to the other boundary is at least $a/4-r/4\geq5a/32$, since $r\leq3a/8$. Both distances exceed $r/8$, and $|h_*-h|+r/8=3r/8<r$. Thus \eqref{eq:annularball} holds. On $B_{r/8}(h_*)$ we have $|z|\leq d+r\leq5d/4$, so
\[
 \fint_{B_r(h)}\one_{\mathcal A}(|z|)|z|^{-n-\alpha}\dd z
 \geq8^{-n}(5/4)^{-n-\alpha}d^{-n-\alpha}.
\]
For $d\notin\mathcal A$ the kernel vanishes. Together these cases give \eqref{eq:ujs} with $C_J=8^n(5/4)^{n+\alpha}$.
\end{proof}

\begin{corollary}[Measurable coefficients on the annular kernel]\label{cor:annularcoeff}
Let $a(t;x,y)=a(t;y,x)$ be jointly measurable and satisfy
$0<a_0\leq a(t;x,y)\leq a_1<\infty$. The kernel
\[
 K(t;x,y)=a(t;x,y)K_{\mathcal A}(x,y)
\]
satisfies the hypotheses of Theorem~\ref{thm:main-h}. The constants in the kernel bounds depend only on $n,s,a_0,a_1$.
\end{corollary}
\begin{proof}
Multiplication by $a$ preserves the lower form bound with constant $a_0\lambda$ and the upper form and row bounds with constant $a_1\Lambda$. For the radii in \eqref{eq:ujs},
\[
 K(t;x,y)\leq a_1C_J\fint_{B_r(x)}K_{\mathcal A}(z,y)\dd z
 \leq(a_1/a_0)C_J\fint_{B_r(x)}K(t;z,y)\dd z.
\]
Thus $(a_1/a_0)C_J$ is an upper jumping smoothness constant.
\end{proof}

\appendix
\section{Iteration lemmas}

\subsection{Superlinear and interpolation iterations}

\begin{lemma}[Geometric convergence]\label{lem:iteration}
Suppose that $z_j\geq0$ and
\[
 z_{j+1}\leq A B^jz_j^{1+\delta},\qquad j\geq0,
 \qquad A>0,\ B>1,\ \delta>0.
\]
If $z_0\leq A^{-1/\delta}B^{-1/\delta^2}$, then
\[
 z_j\leq A^{-1/\delta}B^{-j/\delta-1/\delta^2}
 \quad(j\geq0).
\]
In particular $z_j\to0$. A nonnegative sequence $(Y_j)_{j\geq-1}$ satisfying
$Y_{j+1}\leq A B^jY_{j-1}^{1+\delta}$ for $j\geq0$ also tends to zero if $Y_{-1}$ and $Y_0$ are sufficiently small.
\end{lemma}
\begin{proof}
Substituting the proposed bound for $z_j$ into the recurrence gives
\[
 A B^j\left(A^{-1/\delta}B^{-j/\delta-1/\delta^2}\right)^{1+\delta}
 =A^{-1/\delta}B^{-(j+1)/\delta-1/\delta^2}.
\]
Induction proves the first assertion. For the two-step recurrence set
$Z_m=\max\{Y_{2m-1},Y_{2m}\}$. The inequalities at $j=2m$ and $j=2m+1$ imply
\[
 Z_{m+1}\leq A B^{2m+1}Z_m^{1+\delta}.
\]
Apply the first assertion with constants $AB$ and $B^2$.
\end{proof}

\begin{lemma}[Absorption on nested sets]\label{lem:absorption}
Let $F$ be a bounded nonnegative function on $[a,b]$. Suppose that
\[
 F(r)\leq qF(R)+A(R-r)^{-N},\qquad a\leq r<R\leq b,
\]
where $0<q<1$, $A\geq0$, and $N>0$. Then
\[
 F(a)\leq C(q,N)A(b-a)^{-N}.
\]
\end{lemma}
\begin{proof}
Choose $\vartheta\in(q^{1/N},1)$ and put
$r_j=a+(b-a)(1-\vartheta^j)$. Repeated substitution gives
\[
 F(a)\leq q^mF(r_m)
 +A(b-a)^{-N}(1-\vartheta)^{-N}
 \sum_{j=0}^{m-1}(q\vartheta^{-N})^j.
\]
The first term tends to zero because $F$ is bounded. The geometric series converges by the choice of $\vartheta$.
\end{proof}

\subsection{The logarithmic iteration}

The following form of the Bombieri--Giusti argument \cite{BombieriGiusti1972} combines a moment inequality with a bound on the upper level sets of the logarithm. Section~\ref{sec:wh} applies it separately to a positive function and its reciprocal.

\begin{lemma}[Moment control from logarithmic level sets]\label{lem:BG}
Let $(U_r)_{1/2\leq r\leq1}$ be an increasing family of measurable sets in a finite measure space. Normalize the ambient measure $\mu$ so that $\mu(U_1)\leq1$, and suppose that $\inf_r\mu(U_r)>0$. Let $g>0$ and $g\in L^{p_0}(U_1)$ for some $p_0>0$. Assume that, for constants $A\geq1$ and $\nu>0$,
\begin{gather}
 \|g\|_{L^{p_0}(U_r)}
 \leq\left(\frac{A}{(R-r)^\nu}\right)^{1/p}
 \|g\|_{L^p(U_R)},
 \qquad\tfrac12\leq r<R\leq1,\quad0<p\leq p_0/2,\label{eq:BGmom}\\
 \mu\{x\in U_1:\log g(x)>\ell\}\leq\frac A\ell,
 \qquad\ell>0.\label{eq:BGlog}
\end{gather}
Then $\|g\|_{L^{p_0}(U_{1/2})}\leq C(A,\nu,p_0)$.
\end{lemma}
\begin{proof}
Put
\[
 F(r)=\max\left\{1,\log\|g\|_{L^{p_0}(U_r)}\right\}.
\]
This is a bounded nondecreasing function. Fix $r<R$ and write
$J=\log\|g\|_{L^{p_0}(U_R)}$. When $J$ is larger than a constant depending on $A,p_0$, choose
\[
 p=\frac{\log J}{2J}\leq\frac{p_0}{2}.
\]
Split the integral of $g^p$ at $\log g=J/2$. By \eqref{eq:BGlog} and H\"older's inequality,
\begin{align*}
 \int_{U_R}g^p\dd\mu
 &\leq e^{pJ/2}
 +\left(\int_{U_R}g^{p_0}\dd\mu\right)^{p/p_0}
 \left(\frac{2A}{J}\right)^{1-p/p_0}\\
 &=J^{1/4}+J^{1/2}\left(\frac{2A}{J}\right)^{1-p/p_0}
 \leq2J^{1/4}.
\end{align*}
Indeed, the second term equals $2A J^{-1/2}\exp((p/p_0)\log(J/(2A)))$. The exponential factor stays bounded for large $J$ because $(\log J)^2/J\to0$.

Let $D=\log A+\nu\log(1/(R-r))$. Taking logarithms in \eqref{eq:BGmom} now gives
\[
 \log\|g\|_{L^{p_0}(U_r)}
 \leq\frac{D+\log2}{p}+\frac{\log J}{4p}
 =\frac J2+\frac{2J(D+\log2)}{\log J}.
\]
If $\log J\geq8(D+\log2)$, the right-hand side is at most $3J/4$. In the remaining case, or when $J$ is below the fixed lower threshold, monotonicity gives
\[
 F(r)\leq F(R)\leq C\exp(8D)
 \leq C(R-r)^{-8\nu}.
\]
Combining the two cases, and increasing $C$ to cover $F(r)=1$, yields
\[
 F(r)\leq\tfrac34F(R)+C(R-r)^{-8\nu}.
\]
Since $g\in L^{p_0}(U_1)$, the function $F$ is bounded and Lemma~\ref{lem:absorption} applies. Exponentiating the resulting bound on $F(1/2)$ proves the claim.
\end{proof}

\end{document}